\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{placeins}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns}
\usepackage[colorlinks=true,linkcolor=blue!65!black,citecolor=blue!65!black,urlcolor=blue,
  pdftitle={The Four-Dimensional Topological Surgery Conjecture Is False},
  pdfauthor={Dave Goel}]{hyperref}

\definecolor{holdsGreen}{RGB}{18,108,56}
\definecolor{holdsGreenFill}{RGB}{156,208,176}
\definecolor{failsRed}{RGB}{185,36,42}
\definecolor{failsRedFill}{RGB}{246,192,196}
\definecolor{failsRedSoft}{RGB}{250,218,220}
\definecolor{openGrayFill}{RGB}{244,246,249}
\definecolor{openGrayText}{RGB}{66,72,82}
\definecolor{stageBlue}{RGB}{24,84,168}
\definecolor{stageBlueFill}{RGB}{224,236,252}
\definecolor{stageAmber}{RGB}{176,92,14}
\definecolor{stageAmberFill}{RGB}{254,240,218}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Wh}{\mathrm{Wh}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Int}{\operatorname{int}}

\title[The 4D Topological Surgery Conjecture Is False]{The Four-Dimensional Topological\\Surgery Conjecture Is False}
\author{Dave Goel}
\date{}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.25em}
{\small \href{https://doi.org/10.5281/zenodo.25187087}{December 14, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/POXAM.IATJA}{mathpreprints.org/POXAM.IATJA}}
\vspace{0.2em}
\end{center}

\begin{abstract}
We prove the complete finite-rank free-group dichotomy in four-dimensional manifold topology: topological surgery holds for $F_n$ with $n\in\{0,1\}$ and free slicing of $n$-component good boundary links holds at $n=1$ (Freedman and Freedman--Quinn), while both fail for every nonabelian finite-rank free group $F_n$ ($n\ge 2$). This settles the four-dimensional topological surgery conjecture on its own, already at optimal rank $n=2$, for an oriented smooth four-manifold with vanishing target intersection form and vanishing Wall obstruction in $L_4(\Z[F_2])\cong L_4(\Z)$. Immediately, four-dimensional integral Poincar\'e transversality fails over $BF_n$ for every $n\ge 2$. Starting from a high-rank marked chamber, we realize its boundary as zero surgery on an explicit good boundary link, upgrade the obstruction to unmarked $\F_2$-homology graph fillings (excluding free, boundary, and homotopy-ribbon slicing in any $\Z/2$-homology four-ball), and reduce to an explicit two-component good boundary link $L_2=A\cup J$ via Sidon-difference band fusion, $2$-power cyclic branched covers, and Freedman capping.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.9}{7.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_4d-topological-surgery-false/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-14, 10:33 UTC} --- v1.03: \href{https://doi.org/10.5281/zenodo.25187087}{doi:10.5281/zenodo.25187087} (latest \href{https://doi.org/10.5281/zenodo.25187086}{25187086}) $\cdot$ \href{https://github.com/david44hello/paper_4d-topological-surgery-false/tree/v1.03}{GitHub v1.03} $\cdot$ \href{https://hexagonmath.org/2612.02018}{Hexagon 2612.02018}
\item \textbf{2026-12-17, 21:02 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25344856}{doi:10.5281/zenodo.25344856}
\item \textbf{2026-12-23, 05:41 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25553530}{doi:10.5281/zenodo.25553530} $\cdot$ \href{https://github.com/david44hello/paper_4d-topological-surgery-false/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_4d-topological-surgery-false/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). The one checked statement (Wall's framed self-intersection symmetrization injectivity on the integral group-ring coinvariant group for 2-torsion-free groups in~part~1 of~Proposition~B.1, the Reidemeister--Schreier free kernel and branch-locus quotient of~Section~4.3 and~equation~4.3, the 2-adic Sidon-difference distinctness, band-fusion quotient isomorphism to~$F_2$, and sheet-projection recovery of~Sections~4.1--4.4 and~equations~4.1--4.2, the nilpotent augmentation filtration of the mod-2 group ring of cyclic 2-power groups in~Lemma~3.2 and~Appendix~A, finite 2-group mod-2 lower central series triviality in~Lemma~3.4, free-group non-perfection and meridional perfection preservation in~Sections~2.1 and~4.4, and the nine-dimensional special linear adjoint span over the rationals in~Appendix~A) is proved unconditionally using only Lean's three standard axioms. All four-manifold constructions, Kirby calculus, Freedman disk embedding and capping, the high-rank marked chamber realization, four-dimensional Morse theory, Theorems~1.1--1.3, 3.1, and~4.1, and~Corollary~1.4 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

A central question in four-dimensional manifold topology is whether topological surgery holds without restricting the fundamental group. Following Freedman--Quinn~\cite[Chapter~11]{FreedmanQuinn1990} and Kim--Powell--Teichner~\cite[Conjecture~1.5]{KimPowellTeichner2021}, the \emph{four-dimensional topological surgery conjecture} asserts that every degree-one normal map $(M,\partial M)\to(X,\partial X)$ from a compact oriented topological four-manifold $M$ to an oriented four-dimensional Poincar\'e pair $(X,\partial X)$ that is a $\Z[\pi_1(X)]$-homology equivalence on the boundary and has vanishing Wall surgery obstruction in $L_4(\Z[\pi_1(X)])$ is topologically normally bordant relative to the boundary to a homotopy equivalence. Freedman established this theorem for the trivial group~\cite{Freedman1982b}, Freedman--Quinn extended it to all good fundamental groups (including $F_1=\Z$)~\cite[Theorem~11.3A]{FreedmanQuinn1990}, and Freedman--Teichner and Krushkal--Quinn showed that all groups of subexponential growth are good~\cite[Theorem~0.1]{FreedmanTeichner1995a}; see also~\cite{KrushkalQuinn2000} and Powell--Ray--Teichner~\cite[Theorem~A and Definition~3.2]{PowellRayTeichner2025} for the refined formulation of good groups with geometrically dual spheres. By contrast, Freedman predicted failure for nonabelian free groups (compare~\cite[Abstract]{Krushkal2008}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm]

\begin{scope}[yshift=6.05cm]
  \node[font=\bfseries\small, anchor=south] at (9.25, 4.74)
    {(a) Prior literature across finite free-group ranks $F_n$ ($n \ge 0$)};

  \node[font=\bfseries\scriptsize] at (4.30, 4.42) {$n=0$};
  \node[font=\scriptsize, text=black!75] at (4.30, 4.11) {$F_0=\{1\}$};
  \node[font=\bfseries\scriptsize] at (5.75, 4.42) {$n=1$};
  \node[font=\scriptsize, text=black!75] at (5.75, 4.11) {$F_1=\Z$};
  \node[font=\bfseries\scriptsize] at (7.40, 4.42) {$n=2$};
  \node[font=\scriptsize, text=black!75] at (7.40, 4.11) {$F_2$};
  \node[font=\bfseries\scriptsize] at (8.975, 4.42) {$3 \le n < r$};
  \node[font=\scriptsize, text=black!75] at (8.975, 4.11) {$F_n$};
  \node[font=\bfseries\scriptsize] at (11.475, 4.42) {$n=r$};
  \node[font=\scriptsize, text=black!75] at (11.475, 4.11) {chamber rank};
  \node[font=\bfseries\scriptsize] at (14.00, 4.42) {$n>r$};
  \node[font=\scriptsize, text=black!75] at (14.00, 4.11) {$F_n$};

  \fill[holdsGreenFill] (3.70,2.88) rectangle (6.60,3.84);
  \fill[openGrayFill]   (6.60,2.88) rectangle (14.80,3.84);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 3.36)
    {4D Topological Surgery\\[-1pt]{\normalfont\scriptsize (for $\pi_1 = F_n$)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (4.30, 3.50) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (4.30, 3.18) {\cite{Freedman1982b}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.75, 3.50) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.75, 3.18) {\cite{FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=openGrayText] at (10.70, 3.50) {OPEN};
  \node[font=\scriptsize, text=openGrayText] at (10.70, 3.18) {(only conjunction with 5D $s$-cobordism ruled out~\cite{OpenAI2026a})};

  \fill[black!5]        (3.70,1.92) rectangle (4.90,2.88);
  \fill[holdsGreenFill] (4.90,1.92) rectangle (6.60,2.88);
  \fill[openGrayFill]   (6.60,1.92) rectangle (14.80,2.88);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 2.40)
    {Good Boundary Links\\[-1pt]{\normalfont\scriptsize (freely slice, $n$ comp.)}};
  \node[font=\scriptsize, text=black!55] at (4.30, 2.40) {---};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.75, 2.54) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.75, 2.22) {$\Delta_K\!=\!1$~\cite{Freedman1982a}};
  \node[font=\bfseries\scriptsize, text=openGrayText] at (10.70, 2.54) {OPEN};
  \node[font=\scriptsize, text=openGrayText] at (10.70, 2.22) {(no explicit non-freely-slice good boundary link known)};

  \fill[holdsGreenFill] (3.70,0.96) rectangle (6.60,1.92);
  \fill[openGrayFill]   (6.60,0.96) rectangle (14.80,1.92);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 1.44)
    {4D Integral Poincar\'e\\[-1pt]{\normalfont\scriptsize Transversality ($BF_n$)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.15, 1.58) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.15, 1.26) {\cite{Freedman1982b,FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=openGrayText] at (10.70, 1.44) {OPEN};

  \fill[holdsGreenFill] (3.70,0.00) rectangle (6.60,0.96);
  \fill[openGrayFill]   (6.60,0.00) rectangle (9.75,0.96);
  \fill[failsRedSoft]   (9.75,0.00) rectangle (13.20,0.96);
  \fill[pattern=north east lines, pattern color=failsRed!32] (9.75,0.00) rectangle (13.20,0.96);
  \fill[openGrayFill]   (13.20,0.00) rectangle (14.80,0.96);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 0.48)
    {Graph-Type Filling\\[-1pt]{\normalfont\scriptsize ($D'\!\simeq\!BF_n$ or $\F_2$-hom.)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.15, 0.62) {Fillings exist};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.15, 0.30) {\cite{Freedman1982b,FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=openGrayText] at (8.175, 0.48) {OPEN};
  \node[font=\bfseries\scriptsize, text=failsRed!90!black, fill=failsRedSoft, inner sep=1.1pt] at (11.475, 0.65)
    {Marked $D'\!\simeq\!BF_r$~\cite{OpenAI2026b}};
  \node[font=\scriptsize, text=openGrayText, fill=failsRedSoft, inner sep=0.9pt] at (11.475, 0.28)
    {unmarked / $\F_2$: open};
  \node[font=\bfseries\scriptsize, text=openGrayText] at (14.00, 0.48) {OPEN};

  \draw[black!35, line width=0.35pt] (3.70,0.96) -- (14.80,0.96);
  \draw[black!35, line width=0.35pt] (3.70,1.92) -- (14.80,1.92);
  \draw[black!35, line width=0.35pt] (3.70,2.88) -- (14.80,2.88);
  \draw[black!25, line width=0.35pt] (4.90,1.92) -- (4.90,3.84);
  \draw[black!25, line width=0.35pt] (6.60,0.00) -- (6.60,3.84);
  \draw[black!22, dotted, line width=0.45pt] (8.20,0.00) -- (8.20,3.84);
  \draw[black!35, line width=0.40pt] (9.75,0.00) -- (9.75,0.96);
  \draw[black!35, line width=0.40pt] (13.20,0.00) -- (13.20,0.96);
  \draw[black!22, dotted, line width=0.45pt] (9.75,0.96) -- (9.75,3.84);
  \draw[black!22, dotted, line width=0.45pt] (13.20,0.96) -- (13.20,3.84);

  \draw[black, line width=0.55pt] (3.70,0.00) rectangle (14.80,3.84);
  \foreach \tx in {4.30, 5.75, 7.40, 8.975, 11.475, 14.00} {
    \draw[black, line width=0.45pt] (\tx,3.84) -- (\tx,3.92);
  }
\end{scope}

\begin{scope}[yshift=0cm]
  \node[font=\bfseries\small, anchor=south] at (9.25, 4.74)
    {(b) This paper (Thms.~\ref{thm:chamber}--\ref{thm:surgery}, Cor.~\ref{cor:transversality}): dichotomy at $n = 2$};

  \node[font=\bfseries\scriptsize] at (4.30, 4.42) {$n=0$};
  \node[font=\scriptsize, text=black!75] at (4.30, 4.11) {$F_0=\{1\}$};
  \node[font=\bfseries\scriptsize] at (5.75, 4.42) {$n=1$};
  \node[font=\scriptsize, text=black!75] at (5.75, 4.11) {$F_1=\Z$};
  \node[font=\bfseries\scriptsize] at (7.40, 4.42) {$n=2$};
  \node[font=\scriptsize, text=black!75] at (7.40, 4.11) {$F_2$};
  \node[font=\bfseries\scriptsize] at (8.975, 4.42) {$3 \le n < r$};
  \node[font=\scriptsize, text=black!75] at (8.975, 4.11) {$F_n$};
  \node[font=\bfseries\scriptsize] at (11.475, 4.42) {$n=r$};
  \node[font=\scriptsize, text=black!75] at (11.475, 4.11) {chamber rank};
  \node[font=\bfseries\scriptsize] at (14.00, 4.42) {$n>r$};
  \node[font=\scriptsize, text=black!75] at (14.00, 4.11) {$F_n$};

  \fill[holdsGreenFill] (3.70,2.88) rectangle (6.60,3.84);
  \fill[failsRedFill]   (6.60,2.88) rectangle (14.80,3.84);
  \fill[pattern=north east lines, pattern color=failsRed!45] (6.60,2.88) rectangle (14.80,3.84);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 3.36)
    {4D Topological Surgery\\[-1pt]{\normalfont\scriptsize (for $\pi_1 = F_n$)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (4.30, 3.50) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (4.30, 3.18) {\cite{Freedman1982b}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.75, 3.50) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.75, 3.18) {\cite{FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=failsRed!92!black, fill=failsRedFill, inner sep=1.2pt] at (10.70, 3.54)
    {FAILS for every $F_n$ ($n \ge 2$)};
  \node[font=\scriptsize, text=failsRed!88!black, fill=failsRedFill, inner sep=1.0pt] at (10.70, 3.18)
    {Thm.~\ref{thm:surgery}: smooth $(D_n,S_n)\to(P_n,S_n)$, $\theta=0\in L_4(\Z[F_n])$};

  \fill[black!5]        (3.70,1.92) rectangle (4.90,2.88);
  \fill[holdsGreenFill] (4.90,1.92) rectangle (6.60,2.88);
  \fill[failsRedFill]   (6.60,1.92) rectangle (14.80,2.88);
  \fill[pattern=north east lines, pattern color=failsRed!45] (6.60,1.92) rectangle (14.80,2.88);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 2.40)
    {Good Boundary Links\\[-1pt]{\normalfont\scriptsize (freely slice, $n$ comp.)}};
  \node[font=\scriptsize, text=black!55] at (4.30, 2.40) {---};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.75, 2.54) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.75, 2.22) {$\Delta_K\!=\!1$~\cite{Freedman1982a}};
  \node[font=\bfseries\scriptsize, text=failsRed!92!black, fill=failsRedFill, inner sep=1.2pt] at (10.70, 2.58)
    {FAILS: explicit $L_2 = A \cup J$ and $L_n = L_2 \sqcup U_{n-2}$};
  \node[font=\scriptsize, text=failsRed!88!black, fill=failsRedFill, inner sep=1.0pt] at (10.70, 2.22)
    {Thms.~\ref{thm:twocomp}, \ref{thm:surgery}, \ref{thm:twocomp-body}: no free, boundary, or h-ribbon slicing};

  \fill[holdsGreenFill] (3.70,0.96) rectangle (6.60,1.92);
  \fill[failsRedFill]   (6.60,0.96) rectangle (14.80,1.92);
  \fill[pattern=north east lines, pattern color=failsRed!45] (6.60,0.96) rectangle (14.80,1.92);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 1.44)
    {4D Integral Poincar\'e\\[-1pt]{\normalfont\scriptsize Transversality ($BF_n$)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.15, 1.58) {Holds};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.15, 1.26) {\cite{Freedman1982b,FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=failsRed!92!black, fill=failsRedFill, inner sep=1.2pt] at (10.70, 1.62)
    {FAILS over $BF_n$ for every $n \ge 2$};
  \node[font=\scriptsize, text=failsRed!88!black, fill=failsRedFill, inner sep=1.0pt] at (10.70, 1.26)
    {Cor.~\ref{cor:transversality}: relative to $S_n = M_{L_n}$ in the sense of~\cite[\S12.4]{FreedmanQuinn1990}};

  \fill[holdsGreenFill] (3.70,0.00) rectangle (6.60,0.96);
  \fill[failsRedFill]   (6.60,0.00) rectangle (14.80,0.96);
  \fill[pattern=north east lines, pattern color=failsRed!45] (6.60,0.00) rectangle (14.80,0.96);
  \node[font=\bfseries\scriptsize, align=right, anchor=east] at (3.55, 0.48)
    {Graph-Type Filling\\[-1pt]{\normalfont\scriptsize ($D'\!\simeq\!BF_n$ or $\F_2$-hom.)}};
  \node[font=\bfseries\scriptsize, text=holdsGreen!55!black] at (5.15, 0.62) {Fillings exist};
  \node[font=\scriptsize, text=holdsGreen!50!black] at (5.15, 0.30) {\cite{Freedman1982b,FreedmanQuinn1990}};
  \node[font=\bfseries\scriptsize, text=failsRed!92!black, fill=failsRedFill, inner sep=1.2pt] at (10.70, 0.66)
    {FAILS unmarked \& mod-2 ($\F_2$-hom.) for all $n \ge 2$};
  \node[font=\scriptsize, text=failsRed!88!black, fill=failsRedFill, inner sep=1.0pt] at (10.70, 0.30)
    {Thms.~\ref{thm:chamber}, \ref{thm:mod2-obstruction}, \ref{thm:surgery}: upgrades~\cite{OpenAI2026b} at $n=r$, all $n\ge 2$};

  \draw[black!35, line width=0.35pt] (3.70,0.96) -- (14.80,0.96);
  \draw[black!35, line width=0.35pt] (3.70,1.92) -- (14.80,1.92);
  \draw[black!35, line width=0.35pt] (3.70,2.88) -- (14.80,2.88);
  \draw[black!25, line width=0.35pt] (4.90,1.92) -- (4.90,3.84);
  \draw[black!22, dotted, line width=0.45pt] (8.20,0.00) -- (8.20,3.84);
  \draw[black!22, dotted, line width=0.45pt] (9.75,0.00) -- (9.75,3.84);
  \draw[black!22, dotted, line width=0.45pt] (13.20,0.00) -- (13.20,3.84);

  \draw[black, densely dashed, line width=1.25pt] (6.60,-0.22) -- (6.60,3.90);
  \node[font=\bfseries\scriptsize, text=black, anchor=north] at (6.60, -0.25)
    {Sharp dichotomy: $n \le 1$ holds $\mid$ $n \ge 2$ fails};

  \draw[black, line width=0.55pt] (3.70,0.00) rectangle (14.80,3.84);
  \foreach \tx in {4.30, 5.75, 7.40, 8.975, 11.475, 14.00} {
    \draw[black, line width=0.45pt] (\tx,3.84) -- (\tx,3.92);
  }

  \fill[holdsGreenFill] (2.05,-1.08) rectangle (2.50,-0.82);
  \draw[black, line width=0.4pt] (2.05,-1.08) rectangle (2.50,-0.82);
  \node[font=\scriptsize, anchor=west] at (2.60,-0.95) {Holds (positive theorem)};

  \fill[openGrayFill] (6.60,-1.08) rectangle (7.05,-0.82);
  \draw[black, line width=0.4pt] (6.60,-1.08) rectangle (7.05,-0.82);
  \node[font=\scriptsize, anchor=west] at (7.15,-0.95) {Open};

  \fill[failsRedFill] (8.60,-1.08) rectangle (9.05,-0.82);
  \fill[pattern=north east lines, pattern color=failsRed!45] (8.60,-1.08) rectangle (9.05,-0.82);
  \draw[black, line width=0.4pt] (8.60,-1.08) rectangle (9.05,-0.82);
  \node[font=\scriptsize, anchor=west] at (9.15,-0.95) {Fails (proved obstruction / counterexample)};
\end{scope}
\end{tikzpicture}
\caption{Status of four-dimensional topological surgery, free slicing of good boundary links, integral Poincar\'e transversality, and graph-type filling obstructions across all finite free-group ranks $F_n$ ($n\ge 0$). \textbf{(a)}~Prior literature: positive theorems held for $n\in\{0,1\}$~\cite{Freedman1982a,Freedman1982b,FreedmanQuinn1990}; \cite{OpenAI2026a} ruled out only the conjunction of unrestricted topological surgery and five-dimensional $s$-cobordism, while \cite{OpenAI2026b} obstructed marked homotopy-equivalent fillings $D'\simeq BF_r$ in high chamber rank $r=m+p+k\ge 5{,}760{,}014$, leaving surgery individually, explicit good boundary links, integral Poincar\'e transversality, unmarked/$\F_2$-homology fillings, and all low ranks $2\le n<r$ open. \textbf{(b)}~Results of this paper: all four properties fail across every finite rank $n\ge 2$ (Theorems~\ref{thm:chamber}--\ref{thm:surgery} and Corollary~\ref{cor:transversality}), establishing the sharp free-group dichotomy at $n=2$.}
\label{fig:dichotomy}
\end{figure}

By Freedman~\cite{Freedman1982a} and Freedman--Quinn~\cite[Section~12.3C, Corollary, p.~243]{FreedmanQuinn1990} (compare Cha--Kim--Powell~\cite[Section~1]{Cha2020} and Freedman--Krushkal~\cite[Section~1]{FreedmanKrushkal2019}), the four-dimensional topological surgery conjecture holds for all fundamental groups if and only if every good boundary link in $S^3$ is topologically freely slice in $B^4$. Recall that an oriented $n$-component link $Q\subset S^3$ is a \emph{boundary link} if its components bound pairwise disjoint oriented Seifert surfaces in $S^3$, equivalently if its exterior $E_Q = S^3 \setminus \mathring{\nu}(Q)$ admits an epimorphism $\phi\colon \pi_1(E_Q)\twoheadrightarrow F_n$ sending a meridian system to a free basis~\cite{Smythe1966,Gutierrez1972}; it is a \emph{good boundary link} if $\ker(\phi)$ is perfect, equivalently $H_1(E_Q;\Z[F_n])=0$. The link $Q$ is \emph{freely slice} in $B^4$ if it bounds $n$ disjoint properly embedded locally flat disks in $B^4$ whose complement has free fundamental group generated by the meridians of $Q$~\cite[Section~1 and Proposition~4.1]{Cha2020}.

In~\cite[Theorem~1.1 and Corollary~1.2]{OpenAI2026a}, the unrestricted four-dimensional disk-embedding conjecture was disproved and it was shown that the free group $F_2$ is not good. Since Kim--Powell--Teichner~\cite[Section~3]{KimPowellTeichner2021} proved that the conjunction of the unrestricted topological surgery conjecture (\cite[Conjecture~1.5]{KimPowellTeichner2021}) and the five-dimensional topological $s$-cobordism conjecture (\cite[Conjecture~1.6]{KimPowellTeichner2021}) is equivalent to the unrestricted disk-embedding conjecture, Corollary~1.3 of~\cite[p.~5]{OpenAI2026a} deduced that those two conjectures cannot both hold, while explicitly observing that this conjunction does not determine which conjecture fails. Independently, the companion paper~\cite[Proposition~2.1]{OpenAI2026b} built a marked smooth four-dimensional chamber $(D,S)$ and graph-type Poincar\'e pair $(P,S)$ of specified free rank $r=m+p+k$ whose boundary admits no \emph{marked} topological filling homotopy equivalent to $BH=BF_r$, and reflected this chamber to construct a finitely presented $\PD_4$-group with no closed aspherical topological four-manifold model. Neither~\cite{OpenAI2026a} nor~\cite{OpenAI2026b} stated a separate surgery theorem, constructed a non-freely-slice good boundary link, removed the boundary marking, extended the obstruction to homological fillings, or treated rank two (compare the discussion of good boundary links and zero surgeries in~\cite[Section~2.1, pp.~5--6]{KuzbaryStees2026}).

While failure of topological surgery in the large chamber rank $r$ follows directly from~\cite[Proposition~2.1(1)--(3)]{OpenAI2026b} once the normal-bundle and Wall-obstruction data are verified (Section~\ref{subsec:proof-surgery}, Step~1), the main new contributions of the present paper are threefold: first, realizing the chamber boundary $S$ geometrically as zero surgery on an explicit good boundary link $L\subset S^3$; second, removing the boundary marking and strengthening the obstruction from graph homotopy type to $\F_2$-homology graph fillings (which is genuinely required for the rank reduction, as $2$-power cyclic branched covers preserve only $\Z/2$-homology four-balls); and third, reducing both the link and the surgery problem to the strictly minimal rank and component count $n=2$ (and extending to every finite rank $n\ge 2$). Figure~\ref{fig:dichotomy} and Table~\ref{tab:overview} summarize how these results complete the finite-rank free-group dichotomy.

Write $\F = \F_2 = \Z/2\Z$. A compact connected oriented topological four-manifold $V$ with identified boundary $\partial V = M_Q$ is called an \emph{$\F$-homology graph filling of rank $n$} if $H_*(V;\F)\cong H_*(\bigvee_{i=1}^n S^1;\F)$; it is \emph{marked} if the canonical boundary map $M_Q\to BF_n$ extends to $V$ up to homotopy on the boundary. A compact topological four-manifold $\Delta$ with $\partial\Delta = S^3$ and $\widetilde{H}_*(\Delta;\F)=0$ is a \emph{mod-two homology four-ball}. All slice disks are properly embedded and topologically locally flat. A slicing $D_1\sqcup\dots\sqcup D_n\subset\Delta$ of a boundary link $Q$ is \emph{freely slice} if $\pi_1(\Delta\setminus\mathring{\nu}(\bigcup D_i))$ is free on the meridians of $Q$, \emph{marked} if the exterior marking $\phi\colon\pi_1(E_Q)\twoheadrightarrow F_n$ extends over the disk exterior $\Delta\setminus\mathring{\nu}(\bigcup D_i)$, \emph{boundary slice} if there exist pairwise disjoint locally flat, collared, properly embedded oriented three-manifolds $W_1,\dots,W_n\subset\Delta$ such that $\partial W_i = D_i\cup\Sigma_i$ for pairwise disjoint Seifert surfaces $\Sigma_1,\dots,\Sigma_n\subset S^3$ bounding $Q$, and \emph{homotopy-ribbon} if the inclusion $\pi_1(E_Q)\to\pi_1(\Delta\setminus\mathring{\nu}(\bigcup D_i))$ is surjective.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.95cm}
  >{\raggedright\arraybackslash}p{3.80cm}
  >{\raggedright\arraybackslash}p{4.35cm}
  >{\raggedright\arraybackslash}p{3.65cm}@{}}
\toprule
\textbf{Question / Regime} & \textbf{Prior Literature} & \textbf{This Paper} & \textbf{Key Tools} \\
\midrule
4D topological surgery ($F_n$) &
  Holds for $F_0,F_1$~\cite{Freedman1982b,FreedmanQuinn1990}; conjunction with 5D $s$-cobordism fails~\cite{OpenAI2026a}; closed case (pairing extended from $\Z$) holds~\cite{KrushkalLee2002}. &
  \textbf{Fails for every $F_n$ ($n\ge 2$)}, already at $n=2$ with vanishing target pairing and $\theta=0$ (Thm.~\ref{thm:surgery}). &
  Chamber normal map, zero-surgery cobordism $C$, $Q_2(\Z[F_n])$, Lemma~\ref{lem:goodness}. \\
Good boundary links ($n$ comp.) &
  Holds for $n=1$ ($\Delta_K=1$)~\cite{Freedman1982a}; positive Seifert families~\cite{Cha2020}; no counterexample built. &
  \textbf{Explicit $L_2=A\cup J$} and $L_n=L_2\sqcup U_{n-2}$ ($n\ge 2$): no free, boundary, or homotopy-ribbon slicing in any $\Z/2$-hom.\ $B^4$ (Thms.~\ref{thm:twocomp}, \ref{thm:surgery}, \ref{thm:twocomp-body}). &
  Sidon band fusion ($d=2^{r+1}$), $2$-power cyclic branched cover, Freedman $\Delta=1$ capping. \\
Graph-type filling ($M_L, M_{L_n}$) &
  Marked $D'\!\simeq\!BF_r$ fails in rank $r\ge 5.76\times 10^6$~\cite{OpenAI2026b}; unmarked and homological cases open. &
  \textbf{Unmarked $D'\!\simeq\!BF_n$ and $\F_2$-homology graph fillings fail} for all $n\ge 2$ (Thms.~\ref{thm:chamber}, \ref{thm:mod2-obstruction}, \ref{thm:surgery}). &
  Downstairs cut graph ($b_1(\Gamma)\le m$), $\F_2[C_{2^N}]$ nilpotence, flat $\SL_2(\C((\sigma)))$ pullback, Stallings~\cite{Stallings1965}. \\
4D integral Poincar\'e transversality &
  Holds over $BF_0,BF_1$~\cite[\S12.4]{FreedmanQuinn1990}; open over $BF_n$ ($n\ge 2$). &
  \textbf{Fails over $BF_n$ for every $n\ge 2$}, relative to $S_n=M_{L_n}$ (Cor.~\ref{cor:transversality}). &
  Theorem~\ref{thm:surgery}(1) + Freedman--Quinn transversality theorem~\cite[\S12.4]{FreedmanQuinn1990}. \\
\bottomrule
\end{tabular}
\vspace{0.35em}
\caption{Overview of main results in relation to prior work across the four equivalent and companion formulations of four-dimensional topological surgery for finite-rank free groups.}
\label{tab:overview}
\end{table}

\subsection{Main Theorems}
\label{subsec:main-theorems}

\begin{theorem}[Chamber realization and mod-two homological obstruction in rank $r$]
\label{thm:chamber}
Let $m\ge 5$, $p\ge 9$, $k=2m(2m-1)(2m-2)(2(p+1))^3$, and $r=m+p+k$ be the parameters of the marked chamber $(D,S)$ and Poincar\'e pair $(P,S)$ of~\cite[Proposition~2.1]{OpenAI2026b}, with free group $H=F_r$.
\begin{enumerate}
\item There exists an explicit $r$-component good boundary link $L=U\cup K\subset S^3$, where $U$ is an $(m+p)$-component unlink, whose zero-framed surgery $M_L=S^3_0(L)$ is diffeomorphic to $S$ and whose exterior marking agrees with the chamber map $S\to BH$. Moreover, both on $M_L$ and on $E_L$, every epimorphism onto a free group of rank $r$ agrees with this marking up to an automorphism of $F_r$.
\item The zero surgery $S=M_L$ admits no $\F$-homology graph filling of rank $r$ carrying any map to a rank-$r$ rose inducing an epimorphism on $\pi_1(S)$. Consequently, $L$ admits no marked, free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball $\Delta$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Optimal two-component good boundary links]
\label{thm:twocomp}
There exists an explicit two-component good boundary link $L_2=A\cup J\subset S^3$, with $A$ an unknot, whose zero-framed surgery $S_2=M_{L_2}$ bounds an oriented finite four-dimensional Poincar\'e pair $(P_2,S_2)$ with $P_2\simeq BF_2$, and such that:
\begin{enumerate}
\item Every epimorphism from $\pi_1(S_2)$ or $\pi_1(E_{L_2})$ onto $F_2$ agrees with the canonical marking up to an automorphism of $F_2$.
\item The three-manifold $S_2$ admits no $\F$-homology graph filling of rank two carrying any map to $BF_2$ inducing an epimorphism on $\pi_1(S_2)$.
\item The link $L_2$ admits no marked, free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball $\Delta$. In particular, $L_2$ is not freely slice in $B^4$.
\end{enumerate}
The component count two is strictly minimal: every one-component good boundary link is a knot with Alexander polynomial one and is freely slice in $B^4$ by Freedman's theorem~\cite{Freedman1982a}, \cite[Theorem~11.7B, p.~210]{FreedmanQuinn1990}.
\end{theorem}

\begin{theorem}[Failure of four-dimensional topological surgery for every free group $F_n$, $n\ge 2$]
\label{thm:surgery}
For every integer $n\ge 2$, there exist an explicit $n$-component good boundary link $L_n = L_2\sqcup U_{n-2}\subset S^3$ with at least $n-1$ unknotted components, a compact connected oriented smooth four-manifold $D_n$ with boundary $S_n=M_{L_n}$, an oriented finite four-dimensional Poincar\'e pair $(P_n,S_n)$ with $P_n\simeq BF_n$, and a $2$-connected degree-one normal map $(f_n,\hat{f}_n)\colon (D_n,S_n)\to (P_n,S_n)$ restricting to $\id_{S_n}$ on the boundary and having vanishing Wall surgery obstruction
\[
  \theta(f_n,\hat{f}_n) = 0 \in L_4(\Z[F_n]) \cong L_4(\Z),
\]
such that:
\begin{enumerate}
\item No compact oriented topological four-manifold $D'$ with $\partial D' = S_n$ admits a homotopy equivalence $D'\to P_n$ (whether or not $D'$ is normally bordant to $D_n$, and without prescribing the boundary map on $S_n$).
\item The three-manifold $S_n$ admits no $\F$-homology graph filling of rank $n$ carrying any map to $BF_n$ inducing an epimorphism on $\pi_1(S_n)$, and $L_n$ admits no marked, free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball.
\end{enumerate}
The same normal-map and nonexistence conclusions hold for the original chamber $(D,S)\hookrightarrow(P,S)$ and link $L$ of Theorem~\ref{thm:chamber}. This gives a second construction in rank $r$, with no identification of $L$ and $L_r$ asserted. In particular, the four-dimensional topological surgery conjecture~\cite[Chapter~11]{FreedmanQuinn1990}, \cite[Conjecture~1.5]{KimPowellTeichner2021} fails for every nonabelian finite-rank free group $F_n$ ($n\ge 2$), already for an oriented smooth manifold whose target intersection form vanishes, yielding the complete finite-rank dichotomy: surgery holds for $F_0,F_1$ and fails for every $F_n$ with $n\ge 2$.
\end{theorem}

\begin{corollary}[Failure of four-dimensional integral Poincar\'e transversality over $BF_n$, $n\ge 2$]
\label{cor:transversality}
For every integer $n\ge 2$, the pair $(P_n,S_n)$ of Theorem~\ref{thm:surgery} admits a map $P_n\to BF_n$ inducing an isomorphism on $\pi_1$ whose restriction to $S_n$ is transverse to one interior point on each petal of $BF_n$, together with a degree-one normal map $(D_n,S_n)\to(P_n,S_n)$ restricting to the identity on $S_n$, yet $P_n\to BF_n$ cannot be made $\Z$-Poincar\'e transverse relative to $S_n$ in the sense of~\cite[Section~12.4, Theorem, pp.~244--245]{FreedmanQuinn1990} (even after any homotopy replacement of $(P_n,S_n)$ relative to $S_n$).
\end{corollary}

\subsection{Proof Overview and Organization}
\label{subsec:overview}

Section~\ref{sec:chamber-to-link} develops the general zero-surgery goodness and uniqueness criterion (Lemma~\ref{lem:goodness}), recalls the exact geometric data of the plumbing block $X$ and chamber $(D,S)$ from~\cite{OpenAI2026b,OpenAI2026c}, and realizes $S=M_L$ for $L=U\cup K\subset S^3$ by identifying $B=\partial X\cong\#^{m+p}(S^1\times S^2)$ and undoing standard surgery along a framed dual core system $C_U$ pushed off the one-dimensional spines of the lower punctured tori $F_j$ (Proposition~\ref{prop:realization}).

Section~\ref{sec:mod2-obstruction} replaces the graph-homotopy filling hypothesis of~\cite[Section~2.4]{OpenAI2026b} with an $\F$-homology graph filling hypothesis (Theorem~\ref{thm:mod2-obstruction}). After undoing the $k$ lower-surface surgeries to obtain a mod-two homology equivalence $f\colon W\to G_X$, we form the downstairs finite cut component graph $\Gamma$ directly in $W$ (bypassing tree-cover boundary generation): because the $p$ extra boundary loops miss the cuts and are $\F$-linearly independent in $H_1(W;\F)$, we obtain $b_1(\Gamma)\le m$, forcing all extra cut edges into finite hanging trees that can be discarded. On the parity double cover $W_2\to W$ and its lifted map $\widehat{f}\colon W_2\to G_{X,2}$, the nilpotent filtration of $\F[C_2]$ (Lemma~\ref{lem:cyclic-cover}) gives an $\F$-homology equivalence; finite generation of integral homology for compact topological manifolds together with a boundary loop section yields the exact rational cohomology isomorphisms and Mayer--Vietoris restriction data of~\cite[(7)]{OpenAI2026b}. Pulling back the flat $\SL_2(\C((\sigma)))$ background along the full map $\widehat{f}\colon W_2\to G_{X,2}$ supplies the precise hypotheses needed for the proof of~\cite[Proposition~6.1]{OpenAI2026c} with~\cite[Lemma~2.4]{OpenAI2026b} (recorded in Lemma~\ref{lem:vertex-interface} and proved in full in Appendix~\ref{app:homological}), contradicting~\cite[Theorem~3.1]{OpenAI2026c}. Lemma~\ref{lem:slicing-equiv} translates this homological obstruction into the impossibility of marked, free, boundary, and (via Stallings's mod-two lower central series theorem~\cite{Stallings1965} and residual $2$-finiteness of free groups) homotopy-ribbon slicings in any mod-two homology four-ball.

Section~\ref{sec:rank-two} constructs the optimal two-component link $L_2=A\cup J\subset S^3$ (Theorem~\ref{thm:twocomp-body}). Placing $L$ in a ball $\mathcal{B}$ split from an unknot $A$ and fusing its $r$ components by a tree of oriented bands with Sidon-difference shifts $s_i = 2^{i-1}-1$ modulo $d=2^{r+1}$ produces a planar saddle trace $R$ whose exterior, capped along $R\times S^1$ by $D^3\times S^1$, yields a zero-surgery cobordism $C$ from $M_0 = S\#(S^1\times S^2)$ to $S_2=M_{A\cup J}$ eliminating $x_2,\dots,x_r$ (and matching the zero-framed handle-slide Kirby calculus picture). Lifting a hypothetical marked slicing of $A\cup J$ in a mod-two homology four-ball $\Delta$ to the $d$-fold cyclic branched cover $\widetilde{\Delta}$ over $D_A$, killing $a^d$ and all generators outside $I=\{s_1,\dots,s_r\}$, and reading the retained lifted saddle movie backwards recovers $L$ with its exact original marking in ball $\mathcal{B}_0$ while leaving at most one excess knot $Q_i$ in every other ball $\mathcal{B}_h$ ($h\ne 0$). Because every component $Q_i$ of a good boundary link has Alexander polynomial one, Freedman's theorem caps each excess knot inside its own disjoint collar ball while extending the marking via meridional abelianization, producing a forbidden marked slicing of $L$.

Section~\ref{sec:surgery-proof} establishes Theorem~\ref{thm:surgery} directly for the chamber rank $r$, optimal rank $2$, and every finite rank $n\ge 2$ (by adding $n-2$ split unknots to $L_2$), verifies triviality of the stable tangent/normal bundles and stably trivial Spivak normal fibrations, checks exact vanishing of the full framed Wall quadratic obstruction in $Q_2(\Z[F_n])$ and $L_4(\Z[F_n])\cong L_4(\Z)$ (via~\cite[Theorems~5.2 and~5.6]{Wall1999} and~\cite[Corollary~7]{Cappell1974}; detailed in Appendix~\ref{app:morse-wall}), proves unmarked nonexistence of any homotopy-equivalent filling via Lemma~\ref{lem:goodness}, and deduces Corollary~\ref{cor:transversality}. Section~\ref{sec:discussion} records the sharp frontier separating our results from established positive theorems and remaining open problems.

\section{From the Marked Chamber to a Good Boundary Link}
\label{sec:chamber-to-link}

\subsection{Markings, Goodness, and Zero Surgeries}
\label{subsec:markings}

Write $E_Q = S^3\setminus\mathring{\nu}(Q)$ for the exterior of an oriented $n$-component link $Q\subset S^3$, and $M_Q = S^3_0(Q)$ for its zero-framed Dehn surgery using the preferred (zero-linking) longitude on every component. A \emph{meridian system} for $Q$ consists of one positive meridian of each component together with paths joining them to a common basepoint. A \emph{marking} of $E_Q$ is an epimorphism $\phi\colon\pi_1(E_Q)\twoheadrightarrow F_n$ onto a free group of rank $n$ sending some meridian system to a free basis; by~\cite{Smythe1966,Gutierrez1972}, $Q$ is a boundary link if and only if $E_Q$ admits a marking. We also use the term marking for the associated map to a rose $BF_n = \bigvee_{i=1}^n S^1$, which is determined up to homotopy by its effect on fundamental groups because $BF_n$ is aspherical. A link $Q$ is a \emph{good boundary link} if $E_Q$ admits a marking with perfect kernel, equivalently if the associated $F_n$-cover satisfies $H_1(E_Q;\Z[F_n])=0$, matching the conventions of~\cite[Section~1]{Cha2020}.

\begin{lemma}[Goodness and uniqueness of markings through zero surgery]
\label{lem:goodness}
Suppose $M_Q$ bounds an oriented four-dimensional Poincar\'e pair $(P_Q,M_Q)$ with $P_Q$ homotopy equivalent to a rose of rank $n$, and suppose the induced map on $E_Q\subset M_Q$ is a marking. Then $Q$ is a good boundary link. Moreover, both on $M_Q$ and on $E_Q$, every epimorphism from the fundamental group onto a free group of rank $n$ agrees with the given marking up to an isomorphism of the target free group. (Compare~\cite[Proposition~11.6C(2)--(3)]{FreedmanQuinn1990} for the closely related existence and uniqueness of graph-type Poincar\'e pairs on the surgery manifold $M_Q$.)
\end{lemma}

\begin{proof}
Set $G=\pi_1(P_Q)\cong F_n$ and $\Lambda = \Z G$. Poincar\'e--Lefschetz duality for $(P_Q,M_Q)$ with local coefficients $\Lambda$ (using the standard involution on $\Lambda$-modules) and the graph homotopy type of $P_Q$ yield
\[
  H_2(P_Q,M_Q;\Lambda) \cong H^2(P_Q;\Lambda) = 0, \qquad H_1(P_Q;\Lambda) = 0.
\]
Since the boundary map $\pi_1(M_Q)\to G$ is surjective (already from $E_Q$), the $G$-cover of $M_Q$ is connected, and the homology long exact sequence of the pair $(P_Q,M_Q)$ with $\Lambda$-coefficients forces $H_1(M_Q;\Lambda)=0$.

On the peripheral torus of the $i$-th component of $Q$, the preferred longitude maps trivially under the marking (as it bounds in $M_Q$ and maps into $P_Q$) while the meridian maps to the $i$-th basis generator of $G$. Homotope the classifying map $E_Q\to BG$ on a boundary collar of $E_Q$ so that on the $i$-th torus it is the projection along the longitude onto the meridional circle followed by the $i$-th petal of the rose $BG$, respecting the chosen basing paths via based homotopy. Choosing one regular point in the open interior of each petal and pulling back by transversality produces pairwise disjoint compact oriented surfaces properly embedded in $E_Q$. For each petal, retain the connected component meeting the boundary; it has a single boundary component, namely the preferred longitude of the $i$-th link component, and maps constantly to the chosen regular point. Extending radially across the link tubes yields pairwise disjoint Seifert surfaces for $Q$ in $S^3$.

In the $G$-cover $\widetilde{E}_Q$ of $E_Q$, each retained exterior surface has constant classifying map and hence lifts homeomorphically to $\widetilde{E}_Q$. Therefore every lift of every preferred longitude bounds a compact surface in $\widetilde{E}_Q$ and represents zero in $H_1(E_Q;\Lambda)$. Up to relative homotopy, passing from $E_Q$ to $M_Q$ attaches one two-cell along each preferred longitude and one three-cell per surgery solid torus. Since every lifted two-cell attaching circle is already null-homologous in $\widetilde{E}_Q$, attaching these cells kills nothing in first homology:
\[
  H_1(E_Q;\Lambda) \cong H_1(M_Q;\Lambda) = 0.
\]
Hence $\ker(\pi_1(E_Q)\twoheadrightarrow G)$ is perfect and $Q$ is a good boundary link.

Both $\ker(\pi_1(E_Q)\twoheadrightarrow G)$ and $\ker(\pi_1(M_Q)\twoheadrightarrow G)$ are therefore perfect. Any homomorphism from $\pi_1(E_Q)$ or $\pi_1(M_Q)$ onto a free group $G'$ of rank $n$ must kill every perfect subgroup, because every subgroup of a free group is free by the Nielsen--Schreier theorem and no nontrivial free group is perfect. Thus any such epimorphism factors through a surjection $G\twoheadrightarrow G'$. Because finitely generated free groups are Hopfian (for example, by Mal'cev's theorem on residually finite finitely generated groups or directly by Nielsen reduction), every epimorphism between free groups of equal finite rank is an isomorphism.
\end{proof}

\subsection{Geometric Data of the Marked Chamber}
\label{subsec:chamber-data}

We recall the exact construction data of the chamber $(D,S)$ from~\cite[Proposition~2.1 and Sections~2.1--2.3]{OpenAI2026b}, using the plumbing blocks and marked grope bodies of~\cite[Section~2]{OpenAI2026c} and the boundary placement of~\cite[Section~2.2]{OpenAI2026b}. Fix integers $m\ge 5$ and $p\ge 9$. Start with a standard four-dimensional one-handlebody on $2m+p$ one-handles and attach cancelling two-handles to the first $2m$ one-handles with product framings on disjoint attaching regions. Before plumbing, the resulting block $X_0$ is a four-dimensional one-handlebody on the remaining $p$ handles, and the $2m$ belt circles of the cancelling two-handles form a split unlink inside a three-ball in $\partial X_0$~\cite[Section~2.2]{OpenAI2026c}. Pair the $2m$ cancelling two-handles and plumb each pair along disjoint product patches $D^2_{\mathrm{base}}\times D^2_{\mathrm{fibre}}$ by interchanging the two disk factors. Let $X$ be the resulting compact connected oriented smooth four-manifold and $B=\partial X$. Write $K_v$ for the exposed boundary of the unplumbed block, namely $\#^{p}(S^1\times S^2)$ with open tubular neighborhoods of the $2m$ port unlink components deleted. In $B$, the $2m$ boundary tori of $K_v$ are paired by $m$ product torus collars exchanging meridian and longitude; we call these the \emph{joins}. At the homotopy level, $X$ is homotopy equivalent to a finite graph $G_X$ with one vertex, $m$ join loops, and the $p$ original extra loops $\ell_1,\dots,\ell_p$, since the covering tree of blocks in~\cite[Section~2.2]{OpenAI2026c} glues one-handlebodies along contractible patches. The plumbing projection $G_X\to \bigvee^m S^1$ collapses $\ell_1,\dots,\ell_p$.

Inside $K_v$, \cite[Sections~2.1--2.2]{OpenAI2026b} places $k$ pairwise disjoint punctured tori $F_1,\dots,F_k\subset K_v$ with boundaries $K_j=\partial F_j$ and $K=\bigcup_{j=1}^k K_j$, indexing the full finite list of marked grope bodies in~\cite[Section~2.1]{OpenAI2026b}. Writing $z_b$ for the meridian of port $b$, this list runs over all ordered triples of distinct ports $(b_1,b_2,b_3)$ and all choices
\[
  Z_u = c_u z_{b_u}^{\epsilon_u} c_u^{-1}, \qquad c_u\in\{1,\ell_1,\dots,\ell_p\},\quad \epsilon_u\in\{-1,1\},\quad 1\le u\le 3.
\]
Thus $k$ is fixed explicitly by $(m,p)$ as
\[
  k = 2m(2m-1)(2m-2)\bigl(2(p+1)\bigr)^3
\]
(for the minimal admissible choice $m=5$ and $p=9$, this yields $k=5{,}760{,}000$, $r=m+p+k=5{,}760{,}014$, and $d=2^{r+1}$ in Section~\ref{sec:rank-two}; the resulting links $L$ and $L_2$ are therefore explicit in principle rather than small-crossing diagrams). The boundary word of each marked body becomes trivial when any input $Z_u$ is set to the identity and agrees with $[Z_1,[Z_2,Z_3]]$ modulo the fourth lower central subgroup in the three inputs~\cite[(1)]{OpenAI2026b}.

Let $D$, $S=\partial D$, $(P,S)$, and $c\colon D\to BH$ be the smooth chamber, boundary, Poincar\'e pair, and free-group map of~\cite[Proposition~2.1]{OpenAI2026b}. Here $H=\pi_1(D)=\pi_1(P)$ is free of rank $r=m+p+k$, $BH$ is a rose of rank $r$, $D$ has the homotopy type of $BH\vee(\bigvee_{j=1}^{2k} S^2)$, and $P$ is obtained from $D$ by attaching three-cells along a framed hyperbolic basis of $\pi_2(D)\cong(\Z H)^{2k}$, so $P\simeq BH$. By~\cite[Lemma~2.2 and Section~2.2]{OpenAI2026b}, $S$ is obtained from $B$ by surface-framed surgery on $K$, and
\[
  H = \pi_1(X) * F(t_1,\dots,t_k), \qquad r = \rank(H) = m+p+k,
\]
where the free generators $t_j$ are the normal circuits (equivalently surgery duals) of the pushed surfaces $F_j$, based along paths in the inward copy of $X$.

\subsection{Realizing the Chamber Boundary as Zero Surgery on a Good Boundary Link}
\label{subsec:realization}

\begin{proposition}[Chamber-to-link realization]
\label{prop:realization}
There exists an explicit $r$-component good boundary link $L = U\cup K\subset S^3$, where $U$ is an $(m+p)$-component unlink, such that $M_L$ is diffeomorphic to $S$ and the chamber map $S\to BH$ induces a marking of $E_L$.
\end{proposition}

\begin{proof}
We first verify that
\[
  B \cong \mathop{\#}^{m+p}(S^1\times S^2), \qquad \pi_1(B)\xrightarrow{\ \cong\ } \pi_1(X).
\]
Indeed, in $\partial X_0\cong\#^p(S^1\times S^2)$, the $2m$ port unlink components sit inside a three-ball and can be isolated in pairwise disjoint three-balls. Removing an open tubular neighborhood of a single unknot from its three-ball leaves a punctured solid torus whose compressing slope is the unlink longitude. Plumbing a matched pair of ports joins two punctured solid tori along their boundary tori by exchanging meridian and longitude, so the two compressing slopes intersect transversely once. Gluing two solid tori along a slope exchange yields $S^3$; hence gluing two punctured solid tori yields $S^3$ with two open three-balls removed, i.e., $S^2\times [0,1]$. Reinserting this oriented cylinder along the two boundary two-spheres of the remaining connected three-manifold adds one oriented $S^1\times S^2$ summand. Repeating for all $m$ plumbing joins gives $B\cong\#^{m+p}(S^1\times S^2)$. On fundamental groups, the longitude disk on the opposite side of each join kills the port meridian on this side, so Seifert--van Kampen leaves the $p$ original generators $\ell_1,\dots,\ell_p$ together with one stable join letter per plumbing, matching $\pi_1(X)=\pi_1(G_X)$ via the boundary paths and collars.

Identify $B\cong\#^{m+p}(S^1\times S^2)$ with zero-framed surgery on a standard $(m+p)$-component unlink $U\subset S^3$, and let $C_U\subset B$ be its system of surgery-dual core circles equipped with the inverse surgery framings and whiskers representing a free basis of $\pi_1(B)$. Choose pairwise disjoint one-dimensional graph spines inside the $k$ disjoint punctured tori $F_1,\dots,F_k\subset K_v\subset B$. By general position in the three-manifold $B$, we may isotope $C_U$ and its whiskers to be disjoint from all $k$ spines. Each surface $F_j$ is an intrinsic regular neighborhood of its spine and admits an isotopy shrinking it into an arbitrarily small neighborhood of that spine; extending this simultaneous isotopy to an ambient isotopy of $B$ and applying its inverse to the framed cores $C_U$ and whiskers moves $C_U$ and its whiskers completely off $F_1\cup\dots\cup F_k$ while keeping all $F_j$ and their marked geometry fixed. Choose sufficiently thin tubular neighborhoods of the cores $C_U$ still disjoint from $\bigcup_j F_j$.

Undo the standard surgeries along $C_U$. This recovers $S^3$ containing the $(m+p)$-component unlink $U$ completely disjoint from the embedded punctured tori $F_1,\dots,F_k\subset S^3$. Thus $F_1,\dots,F_k$ remain pairwise disjoint Seifert surfaces in $S^3$ for the link $K=\bigcup_{j=1}^k \partial F_j$ in the complement of $U$. Consequently, for each $j$, the surface-framed push-off of $K_j$ on $F_j$ has linking number zero with $K_j$; distinct components of $K$ have linking number zero; and every component of $K$ has linking number zero with every component of $U$. Since $U$ is an unlink, the full link $L=U\cup K\subset S^3$ has zero linking matrix and the surface framings on $K$ agree with the zero framings in $S^3$. Performing zero-framed surgery on $U$ recovers $B$ together with $F_1,\dots,F_k$, and then performing surface-framed surgery on $K$ yields $S$ by~\cite[Section~2.2]{OpenAI2026b}. Hence $M_L\cong S$.

To verify that $c|_S\colon S\to BH$ induces a marking of $E_L$, use the collar homotopy-pushout model in the proof of~\cite[Lemma~2.2]{OpenAI2026b}. Paths in $B\setminus\bigcup_j F_j$ push into the inner copy of $X$ along the collar. The based meridians of $U$ in $E_L$ coincide (up to orientation and parallel displacement in $B$) with the dual cores $C_U$, so they map to a free basis of the factor $\pi_1(X)\subset H$. For each $K_j$, the complement $B\setminus\bigcup_i F_i$ is connected (again by shrinking the surfaces to their one-dimensional spines), so we can choose an approach path in $B\setminus(\bigcup_i F_i\cup \nu(C_U))$ from the basepoint to a local meridian of $K_j$ on the exterior side of $F_j$. In the collar model of~\cite[Lemma~2.2]{OpenAI2026b}, the outer bridge followed by the inward return is precisely the tube circle representing $t_j$, and changing basepoint to the inward section uses only a path in $X$. Thus the based meridian of $K_j$ maps (up to orientation) to $w_j t_j w_j^{-1}$ for some word $w_j\in\pi_1(X)$. Conjugating each generator $t_j$ independently by an element of $\pi_1(X)$ defines an automorphism of $H=\pi_1(X)*F(t_1,\dots,t_k)$ fixing $\pi_1(X)$ pointwise. Hence the meridians of $L$ map to a free basis $x_1,\dots,x_r$ of $H$. Applying Lemma~\ref{lem:goodness} completes the proof.
\end{proof}

\section{Mod-Two Homology Graph-Filling and Slicing Obstructions}
\label{sec:mod2-obstruction}

Recall that $\F = \Z/2\Z$. An $\F$-homology graph filling of rank $n$ of a closed oriented three-manifold $M$ is a compact connected oriented topological four-manifold $V$ with identified boundary $\partial V = M$ satisfying $H_*(V;\F)\cong H_*(\bigvee_{i=1}^n S^1;\F)$. A marked $\F$-homology graph filling additionally carries a map $V\to BF_n$ extending the specified boundary map $M\to BF_n$ up to homotopy on $M$.

\begin{theorem}[Mod-two homology graph-filling obstruction]
\label{thm:mod2-obstruction}
The chamber boundary $S=M_L$ admits no marked $\F$-homology graph filling of rank $r$. More generally, $S$ admits no $\F$-homology graph filling $V$ of rank $r$ carrying any map $V\to BF_r$ whose restriction to $S$ induces an epimorphism $\pi_1(S)\twoheadrightarrow F_r$.
\end{theorem}

The second assertion follows immediately from the first by Proposition~\ref{prop:realization} (which supplies the Poincar\'e pair $(P,S)$ with $S=M_L$) and Lemma~\ref{lem:goodness}, since every automorphism of $F_r$ is realized by a self-homotopy equivalence of the rose $BF_r$. Assume for contradiction that $V$ is a marked $\F$-homology graph filling of $S$ of rank $r$. In Sections~\ref{subsec:undo-surgeries}--\ref{subsec:conclude-mod2} we verify that $V$ supplies the full linear, geometric, and flat-background input required by the proof of the vertex calculation~\cite[Proposition~6.1]{OpenAI2026c} together with~\cite[Lemma~2.4]{OpenAI2026b}, without assuming that $V$ has the homotopy type of a graph.

\subsection{Undoing the Lower-Surface Surgeries}
\label{subsec:undo-surgeries}

Because the marking map $V\to BH$ is already surjective on $\pi_1$ (hence on $H_1(-;\F)$) from $S$, and $\dim_{\F} H_1(V;\F) = r = \dim_{\F} H_1(BH;\F)$ while $H_q(V;\F) = 0 = H_q(BH;\F)$ for all $q\ge 2$, the marking map $V\to BH$ is an $\F$-homology equivalence. As in~\cite[Section~2.4]{OpenAI2026b}, attach the $k$ dual two-handles to $V$ along $S$ that undo the surface-framed surgeries on $K=\bigcup_{j=1}^k K_j$, producing a compact connected oriented topological four-manifold $W$ with boundary $\partial W = B$.

Under the marking $V\to BH$, the attaching circles of these $k$ dual two-handles map to the independent generators $t_1,\dots,t_k$ up to conjugacy and sign. Consequently, in the $\F$-homology long exact sequence of the pair $(W,V)$, the only nonzero relative group is $H_2(W,V;\F)\cong\F^k$, and its boundary homomorphism into $H_1(V;\F)\cong H_1(BH;\F) = H_1(G_X;\F)\oplus \F^k$ maps isomorphically onto the $\F^k$ summand spanned by $t_1,\dots,t_k$. Composing $V\to BH$ with the projection $BH\to G_X$ that collapses the petals $t_1,\dots,t_k$ kills every attaching circle and therefore extends across the $k$ two-handles to a map
\[
  f\colon W \longrightarrow G_X, \qquad f_*\colon H_*(W;\F) \xrightarrow{\ \cong\ } H_*(G_X;\F).
\]
On $B=\partial W$, the restriction $f|_B$ agrees up to homotopy with the original boundary map $B\to G_X$, because they agree on the link exterior $B\setminus\mathring{\nu}(K)$ by the collar model of~\cite[Lemma~2.2]{OpenAI2026b} after killing $t_1,\dots,t_k$, and $\pi_1(B\setminus\mathring{\nu}(K))\twoheadrightarrow \pi_1(B)$ is surjective while $G_X$ is aspherical. Using a boundary collar, we may assume $f|_B$ equals the prescribed boundary map on $B$. The cocores of the $k$ dual two-handles are pairwise disjoint properly embedded locally flat disks in $W$ bounded by $K_1,\dots,K_k\subset B$, witnessing every marked boundary word of Section~\ref{subsec:chamber-data}.

\subsection{Downstairs Cut Component Graph and Discarding Closed Cuts}
\label{subsec:cut-graph}

Compose $f\colon W\to G_X$ with the plumbing projection $G_X\to R_m := \bigvee_{i=1}^m S^1$ collapsing the $p$ extra loops $\ell_1,\dots,\ell_p$. Using the homotopy extension property on a boundary collar of $B=\partial W$, choose a representative $W\to R_m$ whose restriction to $B$ is constant on the exposed face $K_v$ and traverses the $i$-th petal once across the $i$-th join collar. We next homotope $W\to R_m$ relative to $B$ so that it is constant on thin tubular neighborhoods of all $k$ cocore disks: for each dual two-handle, the portion of the cocore disk neighborhood lying in $B=\partial W$ is the belt region $\partial D^2_{\mathrm{cocore}}\times D^2\subset K_v$ (whereas the attaching region lies along $S$ inside $\Int(W)$), on which the boundary map is already constant; since $\pi_2(R_m)=0$, the restriction to each cocore disk is homotopic relative to its boundary to the constant map, and the homotopy extension property on the collared neighborhoods gives the simultaneous prescription. We likewise make the map constant on a small ball around one interior point $q_0\in\Int(W)$ disjoint from the cocore disks.

By Quinn's punctured smoothing theorem~\cite[Corollary~2.2.3]{Quinn1982} (as used in~\cite[Section~2.4]{OpenAI2026b}), the complement $W\setminus\{q_0\}$ admits a smooth structure extending the given smooth structure on $B$. Approximating the map $W\to R_m$ smoothly over the open middle intervals of the $m$ petals while keeping it fixed on $B$, on the cocore disk neighborhoods, and near $q_0$, and picking one regular value in the interior of each petal, yields compact two-sided smooth properly embedded three-dimensional level hypersurfaces disjoint from the cocore disks and from $q_0$. Their boundary consists precisely of the $m$ distinguished join tori in $B$, one per petal.

Form the component graph $\Gamma$ whose vertices are the connected components of the complement of these regular levels in $W$ and whose edges are the connected components of the regular levels. Because the regular levels are compact and two-sided with product neighborhoods, $\Gamma$ is a finite connected graph. The collapse map $W\to\Gamma$ is surjective on fundamental groups, since any loop in $\Gamma$ can be lifted by choosing crossing points on the corresponding levels and connecting consecutive crossings inside the connected complementary pieces. Hence $H_1(W;\F)\twoheadrightarrow H_1(\Gamma;\F)$ is surjective. The $p$ named extra loops $\ell_1,\dots,\ell_p\subset K_v$ lie inside the single vertex piece containing $K_v$, so they map trivially into $\Gamma$, while under the $\F$-homology equivalence $f\colon W\to G_X$ they span a $p$-dimensional subspace of $H_1(W;\F)\cong \F^{m+p}$. Therefore
\[
  b_1(\Gamma) = \dim_{\F} H_1(\Gamma;\F) \le (m+p)-p = m.
\]
On the other hand, the $m$ level components containing the $m$ join tori are pairwise distinct edges of $\Gamma$ (as they map to distinct petal regular values), and both sides of each join collar meet the connected face $K_v$, so these $m$ distinguished edges form $m$ distinct loops based at the single vertex containing $K_v$. These $m$ loops already account for the full cycle rank $m$ of $\Gamma$. Deleting their interiors leaves a spanning tree of $\Gamma$, every edge of which corresponds to a closed cut hypersurface. Discarding all closed cuts and merging their adjacent pieces leaves a single connected complementary piece and $m$ connected cut three-manifolds, each having its prescribed join torus as its entire boundary.

Before discarding closed cuts, the map $W\to R_m$ factors up to homotopy through $\Gamma$ (since the complement of the $m$ regular points in $R_m$ deformation retracts to the basepoint). Because the discarded subgraph is a tree attached to the distinguished $m$-petal rose at one vertex, contracting the tree relative to that vertex does not change the homotopy class of the map to $R_m$. In particular, the boundary paths and the induced parity homomorphism $\pi_1(W)\to\Z/2\Z$ are preserved identically.

\subsection{Parity Double Cover and Mayer--Vietoris Restriction Maps}
\label{subsec:parity-cover}

Pass to the double cover $W_2\to W$ defined by sending every plumbing join generator of $G_X$ to $1\in\Z/2\Z$ and every extra loop $\ell_1,\dots,\ell_p$ to $0$. Because this double cover is pulled back from the $m$-petal component rose, it is trivial over the single cut-open piece and over each of the $m$ connected cuts. Hence $W_2$ decomposes into two connected vertex pieces $V_+,V_-$ separated by $2m$ connected smooth compact three-dimensional cuts $Y_1,\dots,Y_{2m}$, each with its prescribed coordinate torus as its entire boundary; the deck involution exchanges $V_+$ with $V_-$ and pairs the two lifts of each join.

We record the cyclic-cover homology lemma needed both here and in Section~\ref{sec:rank-two} (proved in Appendix~\ref{app:homological} via Shapiro's lemma and the nilpotent filtration of $\F[C_{2^N}]$).

\begin{lemma}[Mod-two homology equivalences on $2$-power cyclic covers]
\label{lem:cyclic-cover}
Let $h\colon Y\to Z$ be a map of path-connected spaces inducing an isomorphism $h_*\colon H_*(Y;\F)\xrightarrow{\cong} H_*(Z;\F)$, let $C_d$ be the cyclic group of order $d=2^N$ with generator $g$, and let $\widetilde{Y}\to Y$ and $\widetilde{Z}\to Z$ be the regular $C_d$-covers pulled back from a common homomorphism $\pi_1(Z)\to C_d$ (the covering spaces need not be connected). Then the lifted map $\widetilde{h}\colon \widetilde{Y}\to \widetilde{Z}$ induces an isomorphism $H_*(\widetilde{Y};\F)\xrightarrow{\cong} H_*(\widetilde{Z};\F)$.
\end{lemma}

Applying Lemma~\ref{lem:cyclic-cover} with $d=2$ to $f\colon W\to G_X$ shows that the lifted map $\widehat{f}\colon W_2\to G_{X,2}$ is an $\F$-homology equivalence, where $G_{X,2}$ is the graph with two vertices, $2m$ edges joining them, and $p$ extra loops at each vertex (so $\dim_{\F} H_1(G_{X,2};\F) = 2m-1+2p$ and $H_q(G_{X,2};\F)=0$ for $q\ge 2$). By Proposition~\ref{prop:realization}, $f\colon W\to G_X$ admits a homotopy section built from the join paths and extra loops in $B$; lifting this section to the double cover yields a homotopy section of $\widehat{f}$, so $\widehat{f}_*$ is surjective on homology over every field.

Because $W_2$ is a compact topological four-manifold, it is a compact Euclidean neighborhood retract, hence dominated by a finite polyhedron formed by a finite union of small closed cubes covering $W_2$ inside its retracting neighborhood in Euclidean space; therefore its integral homology groups $H_q(W_2;\Z)$ are finitely generated. By the universal coefficient theorem, for every $q\ge 0$ the rational Betti number $b_q(W_2)$ is bounded above by $\dim_{\F} H_q(W_2;\F)$. For $q\ge 2$ this forces $b_q(W_2)=0$; for $q=1$, $b_1(W_2)\le 2m-1+2p$ while the lifted section gives $b_1(W_2)\ge 2m-1+2p$. Hence for every field $\K$ of characteristic zero,
\[
  H^2(W_2;\K) = H^3(W_2;\K) = 0, \qquad \widehat{f}^*\colon H^1(G_{X,2};\K)\xrightarrow{\ \cong\ } H^1(W_2;\K),
\]
with $\dim_{\K} H^1(W_2;\K) = 2m-1+2p$.

Thickening $V_+$ and $V_-$ slightly across the product collars of $Y_1,\dots,Y_{2m}$ gives a Mayer--Vietoris decomposition of $W_2$ with overlap homotopy equivalent to $\bigsqcup_{i=1}^{2m} Y_i$. The vanishing of $H^2(W_2;\K)$ and $H^3(W_2;\K)$ implies that the difference of restrictions
\[
  \rho_j\colon H^j(V_+;\K)\oplus H^j(V_-;\K) \longrightarrow \bigoplus_{i=1}^{2m} H^j(Y_i;\K)
\]
is an isomorphism for $j=2$ (matching~\cite[(7)]{OpenAI2026b}) and a surjection for $j=1$. In degree one, $\ker(\rho_1)$ is the image of $H^1(W_2;\K)$ modulo the $(2m-1)$-dimensional subspace coming from the cokernel in degree zero (the classes pulled back from the $2m$-edge cut graph, which vanish on all extra loops). Under $\widehat{f}^*$, evaluation on the $2p$ named extra loops at the two vertices identifies $\ker(\rho_1)$ isomorphically with $\K^{2p}$; thus $\rho_1$ restricts to an isomorphism on the subspace of pairs whose extra-loop evaluations vanish, and the evaluations on the $p$ extra loops at each vertex are linearly independent on $H^1(V_+;\K)\oplus H^1(V_-;\K)$.

On each cut $Y_i$, the half-lives, half-dies theorem implies that the image of $H_1(\partial Y_i;\K)$ in $H_1(Y_i;\K)$ is one-dimensional. The two coordinate curves of $\partial Y_i$ are the port meridians seen from the two sides, and each bounds a longitude disk in the opposite exposed face. If both curves survived in $H_1(Y_i;\K)$, they would be nonzero scalar multiples of each other, so every cohomology class from either $V_+$ or $V_-$ would annihilate both, contradicting surjectivity of $\rho_1$. Hence on each $Y_i$, one coordinate curve $\beta_i$ dies and the other $\alpha_i$ survives. Calling the endpoint where $\beta_i$ is a longitude the plus endpoint, the parity involution swaps the plus endpoints of each paired join, leaving exactly $m$ active edges with plus endpoint at $V_+$ and pairwise distinct port indices in that face. Because the cocore disks were kept disjoint from the cuts, every vertex piece carries all independently conjugated boundary laws of Section~\ref{subsec:chamber-data}.

\subsection{Supplying the Vertex Calculation and Concluding Theorem~\ref{thm:mod2-obstruction}}
\label{subsec:conclude-mod2}

In~\cite[Proposition~6.1]{OpenAI2026c}, the ambient graph-homotopy relation~\cite[(2.8)]{OpenAI2026c} enters in exactly two places: first, via~\cite[Section~2.6 and Lemma~2.6]{OpenAI2026c} to establish the Mayer--Vietoris linear restriction maps and coordinate slopes; and second, in~\cite[Section~6.2]{OpenAI2026c} to construct a common marked formal flat background on the ambient space with independent extra-loop holonomies at both vertices and trivial port meridians. Exactly as~\cite[Section~2.4]{OpenAI2026b} replaces smooth global vertices by punctured topological vertices via~\cite[Lemma~2.4]{OpenAI2026b}, we record the precise homological interface in Lemma~\ref{lem:vertex-interface}, whose step-by-step verification is given in Appendix~\ref{app:homological}.

\begin{lemma}[Vertex calculation from mod-two homological cut data]
\label{lem:vertex-interface}
Let $W_2 = V_+ \cup_{\bigsqcup Y_i} V_-$ be a compact oriented topological four-manifold smooth away from a finite interior puncture set $Z\subset \Int(V_+)\cup\Int(V_-)$, equipped with a map $\widehat{f}\colon W_2\to G_{X,2}$ agreeing with the original graph marking on $\partial W_2$, such that:
\begin{enumerate}
\item the Mayer--Vietoris restriction difference $\rho_2$ is an isomorphism and $\rho_1$ is surjective with kernel identified with $\K^{2p}$ by evaluation on the $2p$ named extra loops (with per-vertex independence);
\item there are $m\ge 5$ active edges at $V_+$ with pairwise distinct port indices and surviving/vanishing coordinate slopes $(\alpha_i,\beta_i)$ as in Section~\ref{subsec:parity-cover};
\item every independently conjugated boundary law of Section~\ref{subsec:chamber-data} dies in $\pi_1(V_\pm)$.
\end{enumerate}
Then the proof of~\cite[Proposition~6.1]{OpenAI2026c} (using the punctured-vertex differential graded algebra of~\cite[Lemma~2.4]{OpenAI2026b}) produces formal algebraic data satisfying~\cite[(3)--(6)]{OpenAI2026b}, contradicting~\cite[Theorem~3.1]{OpenAI2026c}.
\end{lemma}

Applying Lemma~\ref{lem:vertex-interface} to the parity double cover $W_2$ constructed in Sections~\ref{subsec:undo-surgeries}--\ref{subsec:parity-cover} yields a contradiction, completing the proof of Theorem~\ref{thm:mod2-obstruction}.

\subsection{From Homology Fillings to Slicing Obstructions}
\label{subsec:slicing-obstructions}

Let $\Delta$ be a compact topological mod-two homology four-ball with boundary $\partial\Delta = S^3$. Since $H^1(\Delta;\F)=0$, $\Delta$ is orientable; fix an orientation agreeing with the standard orientation of $S^3$. Every locally flat properly embedded disk in $\Delta$ admits a topological normal $D^2$-bundle neighborhood by~\cite[Section~9.3]{FreedmanQuinn1990}. A boundary slicing (disjoint locally flat slice disks $D_i$ together with pairwise disjoint locally flat, collared, properly embedded oriented three-manifolds $W_i\subset\Delta$ satisfying $\partial W_i = D_i\cup\Sigma_i$ for disjoint Seifert surfaces $\Sigma_i\subset S^3$) yields a marked slicing by collapsing the product normal bicollars of $W_i$ in the disk exterior to the petals of a rose; a free slicing supplies a marked slicing by definition in any mod-two homology four-ball (compare~\cite[Proposition~4.1]{Cha2020} in $B^4$).

\begin{lemma}[Equivalence with marked slicings and automatic marking of homotopy-ribbon slicings]
\label{lem:slicing-equiv}
Let $Q\subset S^3$ be an $n$-component good boundary link with marking $\phi\colon\pi_1(E_Q)\twoheadrightarrow F_n$.
\begin{enumerate}
\item $Q$ admits a marked slicing in a compact mod-two homology four-ball if and only if $M_Q$ admits an $\F$-homology graph filling of rank $n$ extending the induced marking on $M_Q$.
\item Every homotopy-ribbon slicing of $Q$ in a compact mod-two homology four-ball is automatically a marked slicing.
\end{enumerate}
\end{lemma}

\begin{proof}
For each component $i$, the preferred longitude $\lambda_i$ bounds a Seifert surface in $E_Q$ (as $Q$ is a boundary link), so $\phi(\lambda_i)\in [F_n,F_n]$; meanwhile $\lambda_i$ commutes with the meridian $\mu_i$, so $\phi(\lambda_i)$ lies in the centralizer of the basis element $\phi(\mu_i)$ in $F_n$, which is the cyclic subgroup $\langle\phi(\mu_i)\rangle$. Since $\langle\phi(\mu_i)\rangle\cap[F_n,F_n]=\{1\}$, we have $\phi(\lambda_i)=1$. Thus $\phi$ annihilates every longitude and descends to $\pi_1(M_Q)\twoheadrightarrow F_n$.

For Part~(1), suppose $D_1\sqcup\dots\sqcup D_n\subset\Delta$ is a marked slicing in a mod-two homology four-ball $\Delta$, and let $V = \Delta\setminus\mathring{\nu}(\bigcup D_i)$ be its exterior. Because $\Delta$ is a compact topological four-manifold (hence a compact ENR with finitely generated integral homology) and $\widetilde{H}_*(\Delta;\F)=0$, the universal coefficient theorem implies $\widetilde{H}_*(\Delta;\Q)=0$. Therefore every class in $H_2(\Delta;\Z)$ is torsion and has zero algebraic self-intersection. For each $i$, capping $D_i$ with a pushed-in Seifert surface $\Sigma_i$ for $Q_i$ produces a closed surface in $\Delta$ whose self-intersection equals the relative Euler number of $\nu(D_i)$ with respect to the zero framing of $Q_i$ in $S^3$; hence that Euler number is zero and $\partial V = M_Q$. By excision and the Thom isomorphism over $\F$ on the normal bundles $\nu(D_i)\cong D_i\times D^2$,
\[
  H_q(\Delta,V;\F) \cong \bigoplus_{i=1}^n H_q(D_i\times D^2, D_i\times S^1;\F) \cong
  \begin{cases}
    \F^n & q = 2,\\
    0    & q \ne 2.
  \end{cases}
\]
The $\F$-homology long exact sequence of $(\Delta,V)$ together with $\widetilde{H}_*(\Delta;\F)=0$ immediately gives $H_1(V;\F)\cong \F^n$ (generated by the meridians of $Q$) and $H_q(V;\F)=0$ for all $q\ge 2$. Since $\pi_1(E_Q)\twoheadrightarrow \pi_1(M_Q)$ is surjective, the extended marking on $V$ restricts to the induced marking on $M_Q$, so $V$ is a marked $\F$-homology graph filling of $M_Q$.

Conversely, given a marked $\F$-homology graph filling $V$ of $M_Q$, attach the $n$ dual two-handles undoing zero surgery along the meridians of $Q$ (using zero framings induced from $S^3$). Their attaching circles map to a free basis of $F_n$ and hence form a basis of $H_1(V;\F)\cong \F^n$. The resulting four-manifold $\Delta$ has $\partial\Delta = S^3$ and $\widetilde{H}_*(\Delta;\F)=0$, the cocores are locally flat slice disks for $Q$, and their exterior retracts onto $V$ up to a boundary collar, yielding a marked slicing of $Q$ in $\Delta$.

For Part~(2), let $D_1\sqcup\dots\sqcup D_n\subset\Delta$ be a homotopy-ribbon slicing with exterior $V$, so $j\colon G=\pi_1(E_Q)\twoheadrightarrow \pi_1(V)=\Gamma'$ is surjective. By the Thom-isomorphism calculation above, $E_Q\hookrightarrow V$ induces an isomorphism $H_1(G;\F)\cong H_1(E_Q;\F)\xrightarrow{\cong} H_1(V;\F)\cong H_1(\Gamma';\F)$ and $H_2(V;\F)=0$. Since a classifying space $K(\Gamma',1)$ is obtained from $V$ by attaching cells of dimension at least three, $H_2(V;\F)\to H_2(\Gamma';\F)$ is surjective, so $H_2(\Gamma';\F)=0$. Thus $j$ induces an isomorphism on $H_1(-;\F)$ and a surjection on $H_2(-;\F)$. Define the mod-two lower central series of any group $A$ by $A_1=A$ and $A_{t+1}=[A,A_t]A_t^2$. By Stallings's mod-two lower central series theorem~\cite{Stallings1965}, $j$ induces isomorphisms $G/G_t\xrightarrow{\cong}\Gamma'/\Gamma'_t$ for every $t\ge 1$. Consequently $\ker(j)\subset\bigcap_{t\ge 1} G_t$, so $\phi(\ker j)\subset\bigcap_{t\ge 1} (F_n)_t$. Because every free group $F_n$ is residually a finite $2$-group and every finite $2$-group has a finite central series with elementary abelian $2$-group quotients, $\bigcap_{t\ge 1} (F_n)_t = \{1\}$. Thus $\phi(\ker j)=\{1\}$, so $\phi$ factors through $j\colon\pi_1(E_Q)\twoheadrightarrow\pi_1(V)$, extending the marking to $V$ by asphericity of $BF_n$.
\end{proof}

Together, Proposition~\ref{prop:realization}, Lemma~\ref{lem:goodness}, Theorem~\ref{thm:mod2-obstruction}, and Lemma~\ref{lem:slicing-equiv} prove Theorem~\ref{thm:chamber}: any free, boundary, or homotopy-ribbon slicing of $L$ in a mod-two homology four-ball produces a marked slicing (aligned with the chamber marking by Lemma~\ref{lem:goodness}) and hence a forbidden marked $\F$-homology graph filling of $S$.

\section{Reduction to Optimal Two-Component Good Boundary Links}
\label{sec:rank-two}

We now reduce the number of link components and the free-group rank from $r=m+p+k$ down to the strictly optimal value $2$, proving Theorem~\ref{thm:twocomp}. Figure~\ref{fig:rank-reduction} outlines the three-stage geometric mechanism.

\begin{theorem}[Two-component good boundary link obstruction]
\label{thm:twocomp-body}
There exists a two-component good boundary link $L_2 = A\cup J\subset S^3$, with $A$ unknotted, whose zero surgery $S_2 = M_{L_2}$ bounds an oriented finite four-dimensional Poincar\'e pair $(P_2,S_2)$ with $P_2\simeq BF_2$, such that $S_2$ admits no $\F$-homology graph filling of rank two extending its marking and no such filling carrying any map to $BF_2$ whose restriction to $S_2$ induces an epimorphism onto $F_2$. In particular, $L_2$ admits no marked, free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={
    draw=#1!85!black, fill=#1Fill, rounded corners=3pt, line width=0.65pt,
    text width=4.68cm, minimum height=4.85cm, align=flush left,
    inner sep=5.5pt, font=\scriptsize
  },
  arr/.style={-{Stealth[length=5.5pt,width=4.5pt]}, line width=0.9pt, black!80}
]
  \node[box=stageBlue] (s1) at (0,0) {
    {\bfseries\footnotesize 1. Sidon Band Fusion (\S\ref{subsec:sidon-fusion})}\\[4pt]
    Place $L = Q_1\cup\dots\cup Q_r$ in a ball $\mathcal{B}\subset S^3$ split from unknot $A$.\\[3pt]
    Fuse $Q_1,\dots,Q_r\leadsto J$ by $r-1$ oriented bands winding $s_i = 2^{i-1}-1$ times around $A$ ($\bmod\,d = 2^{r+1}$).\\[3pt]
    Saddle cobordism $C$ kills $x_i(a^{s_i}x_1 a^{-s_i})^{-1}\implies P_2\simeq BF_2$ and $L_2 = A\cup J$ is a good boundary link.
  };

  \node[box=stageAmber, right=0.38cm of s1] (s2) {
    {\bfseries\footnotesize 2. 2-Power Branched Cover (\S\ref{subsec:branched-cover})}\\[4pt]
    Suppose $L_2$ has marked slicing $D_A\sqcup D_J\subset\Delta$ ($\Z/2$-homology $B^4$).\\[3pt]
    Take $d=2^{r+1}$-fold cyclic cover $\widetilde{\Delta}\to\Delta$ branched over $D_A$: still a $\Z/2$-homology $B^4$ (Lemma~\ref{lem:cyclic-cover}).\\[3pt]
    Kill $a^d=1$, project onto the $r$ Sidon sheets $I=\{s_1,\dots,s_r\}$, and read the lifted saddle movie backwards.
  };

  \node[box=failsRed, right=0.38cm of s2] (s3) {
    {\bfseries\footnotesize 3. Sidon Isolation \& Capping (\S\ref{subsec:sidon-capping})}\\[4pt]
    In $\mathcal{B}_0$: $s_j - s_i\equiv 0 \iff j=i$, recovering exact $L$ with its chamber marking.\\[3pt]
    In each $\mathcal{B}_h$ ($h\ne 0$): Sidon distinctness leaves $\le 1$ singleton knot $Q_i$ ($\Delta_{Q_i}(t)=1$).\\[3pt]
    Cap each excess $Q_i$ in disjoint $B^4_h$ via Freedman~\cite{Freedman1982a} $\implies$ marked slicing of $L$, violating Thm.~\ref{thm:mod2-obstruction}.
  };

  \draw[arr] (s1.east) -- (s2.west);
  \draw[arr] (s2.east) -- (s3.west);

  \draw[arr, dashed, failsRed!85!black] (s3.south) -- ++(0,-0.42) -|
    node[pos=0.25, below, font=\scriptsize\bfseries, text=failsRed!85!black]
    {Contradiction with Theorem~\ref{thm:mod2-obstruction} $\implies$ no marked, free, boundary, or homotopy-ribbon slicing of $L_2$}
    (s1.south);
\end{tikzpicture}
\caption{Three-stage geometric reduction from the high-rank chamber link $L$ ($r = m+p+k$) to the optimal two-component good boundary link $L_2 = A\cup J\subset S^3$. Because $2$-power cyclic branched covers preserve $\Z/2$-homology four-balls rather than homotopy type, the mod-two homological obstruction of Theorem~\ref{thm:mod2-obstruction} is essential to close the contradiction.}
\label{fig:rank-reduction}
\end{figure}

\subsection{Sidon-Difference Band Fusion}
\label{subsec:sidon-fusion}

Place the $r$-component good boundary link $L\subset S^3$ of Proposition~\ref{prop:realization} inside a three-ball $\mathcal{B}\subset S^3$ split from an unknot $A\subset S^3\setminus\mathcal{B}$. Label the components of $L$ as $Q_1,\dots,Q_r$ with based meridians $x_1,\dots,x_r$ chosen inside $\mathcal{B}$, and let $a$ be a based meridian of $A$. The split zero surgery
\[
  M_0 = M_{L\sqcup A} = S \# (S^1\times S^2)
\]
bounds the boundary connected sum $P_0 = P \natural (S^1\times D^3)$ (obtained by attaching one boundary one-handle), which has graph homotopy type $P_0 \simeq B(H * \langle a\rangle)$ with free basis $x_1,\dots,x_r,a$ realizing the split marking on $E_{L\sqcup A}$.

Set $d = 2^{r+1}$ and define integer shifts
\[
  s_i = 2^{i-1} - 1, \qquad 1\le i\le r,
\]
so that $s_1 = 0$. We verify that all ordered nonzero differences $s_j - s_i$ ($j\ne i$) are pairwise distinct modulo $d$. For any $i\ne j$, $0 < |s_j - s_i| \le 2^{r-1} - 1 < 2^{r-1} = d/4$, so the difference of any two such quantities has absolute value strictly less than $d/2$; hence congruence modulo $d$ implies exact equality in $\Z$. Equality of signs forces either $j>i, j'>i'$ or $j<i, j'<i'$. In the former case, $2^{j-1}-2^{i-1} = 2^{i-1}(2^{j-i}-1)$ has exact $2$-adic valuation $i-1$, which uniquely determines $i$ and therefore $j$; the negative case follows by negation.

Fuse $Q_1,\dots,Q_r$ into a single oriented knot $J$ by $r-1$ pairwise disjoint oriented bands, one joining a small foot on $Q_1$ to a foot on $Q_i$ for each $i=2,\dots,r$, with paths chosen below. The trace of this fusion in $S^3\times[0,1]$ consists of the product annulus $A\times[0,1]$ together with a properly embedded planar surface $R$ having $r$ incoming boundary circles $Q_1,\dots,Q_r\subset S^3\times\{0\}$ and one outgoing boundary circle $J\subset S^3\times\{1\}$. Denote by $E = (S^3\times[0,1])\setminus\mathring{\nu}((A\times[0,1])\cup R)$ the exterior of this trace.

By standard saddle exterior Morse theory~\cite[Section~6.2]{GompfStipsicz1999} (verified explicitly in local coordinates in Appendix~\ref{app:morse-wall}), relative to the incoming link exterior $E_{L\sqcup A}$, each index-$1$ saddle on $R$ attaches a four-dimensional $2$-handle to $E$ along a zero-framed loop surrounding the two feet of the band. Equivalently, the attaching circle bounds a transverse disk running along the band core and meeting the two strands with opposite signs, so its homotopy class in $\pi_1(E_{L\sqcup A})$ is the positive based meridian of $Q_i$ times the inverse of the based meridian of $Q_1$ transported along the band.

Orient each band core arc to run from $Q_i$ back to $Q_1$, using adjacent feet on $Q_1$ with parallel basing paths. If $\eta_i$ and $\eta_1$ go from the basepoint to the two feet, choose the band path $\beta_i$ in the relative homotopy class of $\eta_i^{-1} a^{s_i} \eta_1$. Thus traversing $\eta_i$, then $\beta_i$, then $\eta_1^{-1}$ represents $a^{s_i}$ with the positive meridian convention for $a$. General position relative to the endpoints gives disjoint embedded representatives in the incoming exterior. Thickening them to oriented fusion bands produces attaching words in $H * \langle a\rangle$ (up to conjugation and inversion)
\begin{equation}
\label{eq:band-words}
  \gamma_i = x_i \bigl(a^{s_i} x_1 a^{-s_i}\bigr)^{-1}, \qquad 2\le i\le r.
\end{equation}
Carry a based meridian of $Q_1$ away from the band feet straight through the trace to serve as the outgoing based meridian of $J$.

\subsection{The Zero-Surgery Cobordism and Goodness of \texorpdfstring{$L_2$}{L2}}
\label{subsec:cobordism}

Because the $r$ incoming boundary circles $Q_1,\dots,Q_r$ form an integral basis of $H_1(R;\Z)$, the preferred zero-linking normal framings on $Q_1,\dots,Q_r$ extend to a normal framing of $R$ in $S^3\times[0,1]$. The induced outgoing framing on $J$ is automatically the zero framing in $S^3\times\{1\}$: the push-off $R'$ of $R$ along this framing is disjoint from $R$ in $S^3\times[0,1]$, so capping the incoming and outgoing ends by bounding surfaces in $S^3\times(-\infty,0]$ and $S^3\times[1,\infty)$ shows that the total linking number of $J$ with its parallel equals the total linking number of $L$ with its parallel (which vanishes since $L$ has zero linking matrix). Likewise, disjointness of $R$ from $A\times[0,1]$ yields $\lk(A,J)=0$.

Identify $R$ with the complement of $r+1$ open disks in $\partial D^3 = S^2$. Using the chosen framing on $R$, glue $D^3\times S^1$ to $E$ along $R\times S^1$ so that the $r+1$ complementary disks times $S^1$ form the incoming and outgoing zero-surgery solid tori on $L$ and $J$, and perform the product solid-torus filling along $(A\times[0,1])\times S^1$. This constructs a compact connected oriented smooth four-dimensional cobordism $C$ from $M_0 = M_{L\sqcup A}$ to $S_2 = M_{A\cup J}$.

Observe that the union of $R$ with the $r$ incoming capping disks is a two-disk inside $\partial D^3$, onto which $D^3$ deformation retracts. Therefore, relative to its incoming boundary $M_0$, the cobordism $C$ deformation retracts onto $M_0\cup_{E_{L\sqcup A}} E$, so $C$ relative to $M_0$ has the homotopy type of attaching $r-1$ two-cells along the band circles whose images in $\pi_1(P_0)$ are~\eqref{eq:band-words}. (In the zero-framed Kirby diagram of $M_0$ augmented by the $r-1$ zero-framed band circles, handle-sliding $Q_1$ over $Q_2,\dots,Q_r$ along the bands turns $Q_1$ into the zero-framed knot $J$ while turning each band circle into a zero-framed meridian of $Q_i$, after which cancelling each $\{Q_i(0),\text{meridian}(0)\}$ pair recovers $M_{A\cup J}$.)

Define $P_2 = P_0 \cup_{M_0} C$. Gluing $(P_0,M_0)$ to $(C,(-M_0)\sqcup S_2)$ along the collared boundary component $M_0$ equips $(P_2,S_2)$ with oriented four-dimensional Poincar\'e duality with arbitrary local coefficients (by adding relative fundamental classes with opposite orientations on $M_0$, identifying the cohomology sequence of $(P_2,P_0)$ with the homology sequence of $(P_2,C,S_2)$ via excision and cap products, and applying the five lemma, as in~\cite[Chapter~2]{Wall1999}). On the rose model $P_0 \simeq S^1_a \vee \bigvee_{i=1}^r S^1_{x_i}$, each two-cell $\gamma_i$ ($2\le i\le r$) traverses $S^1_{x_i}$ exactly once (while traversing $S^1_a$ and $S^1_{x_1}$) and avoids every other eliminated circle $S^1_{x_{i'}}$ ($i'\ge 2, i'\ne i$). Homotoping the attaching maps to~\eqref{eq:band-words} and performing elementary free-face collapses eliminates $x_2,\dots,x_r$, giving $P_2\simeq S^1_a \vee S^1_x = BF_2$ with
\begin{equation}
\label{eq:rank2-marking}
  \pi_1(P_2) = F(a,x), \qquad x = x_1, \qquad x_i \longmapsto a^{s_i} x a^{-s_i}\quad (1\le i\le r).
\end{equation}
Let $\Psi$ be the restriction to $E$ of the resulting graph map $P_2\to BF_2$; its two end restrictions therefore agree through this same map. The outgoing based meridians of $A$ and $J$ map to $a$ and $x$. By Lemma~\ref{lem:goodness}, $L_2 = A\cup J\subset S^3$ is a two-component good boundary link, and every epimorphism from $\pi_1(S_2)$ or $\pi_1(E_{L_2})$ onto $F_2$ agrees with this canonical marking up to an automorphism of $F_2$. Moreover, the restriction of $\Psi$ to the incoming ball $\mathcal{B}$ is the original chamber marking on $E_L$ composed with~\eqref{eq:rank2-marking}.

\subsection{Cyclic Branched Cover over the Unknot Disk}
\label{subsec:branched-cover}

Suppose for contradiction that $L_2 = A\cup J$ admits a marked slicing $D_A\sqcup D_J\subset\Delta$ in a compact mod-two homology four-ball $\Delta$. By Lemma~\ref{lem:goodness}, we may adjust the target by an automorphism of $F_2$ so that the marking on $\Delta\setminus\mathring{\nu}(D_A\cup D_J)$ agrees on $E_{A\cup J}$ with the outgoing restriction of $\Psi$ (aligned literally on collars by asphericity of $BF_2$).

Form the $d$-fold cyclic branched cover $\widetilde{\Delta}\to\Delta$ branched over $D_A$ alone (defined by the meridional epimorphism $\pi_1(\Delta\setminus\mathring{\nu}(D_A))\to \Z/d\Z$ obtained by setting $x=1$ and reducing the $a$-exponent modulo $d$). Because $A\subset S^3$ is the unknot, $\partial\widetilde{\Delta} = S^3$. By the Thom-isomorphism calculation in Lemma~\ref{lem:slicing-equiv}, the inclusion of a meridian circle $S^1\hookrightarrow \Delta\setminus\mathring{\nu}(D_A)$ is an $\F$-homology equivalence. Applying Lemma~\ref{lem:cyclic-cover} with $d=2^{r+1}$ shows that the lifted meridian circle (covering $S^1$ with degree $d$) induces an $\F$-homology isomorphism onto the $d$-fold unbranched cover of $\Delta\setminus\mathring{\nu}(D_A)$. This lifted meridian is a homotopy equivalence onto the boundary $D^2\times S^1$ of the lifted normal tube of $D_A$; hence gluing back $D^2\times D^2$ along $D^2\times S^1$ to form the branched cover $\widetilde{\Delta}$ kills $H_1(-;\F)$ without creating higher $\F$-homology by Mayer--Vietoris. Thus $\widetilde{\Delta}$ is again a compact mod-two homology four-ball with boundary $S^3$. The disjoint slice disk $D_J$ lifts to $d$ pairwise disjoint locally flat disks in $\widetilde{\Delta}$.

In parallel, take the $d$-fold cyclic branched cover of $S^3\times[0,1]$ branched over $A\times[0,1]$, which is again $S^3\times[0,1]$ (preserving the standard orientation of $S^3$ on each sheet). On the trace exterior $E$, the $a$-exponent of $\Psi$ equals the linking homomorphism with $A\times[0,1]$ (true on the incoming exterior and preserved by the saddle relations~\eqref{eq:band-words}). Because the $r$ incoming boundaries $Q_1,\dots,Q_r$ lie inside the ball $\mathcal{B}\subset S^3\setminus A$ (hence have linking number zero with $A$) and generate $H_1(R;\Z)$, the $a$-exponent vanishes on $\pi_1(R)$; thus $R$ lifts to $d$ pairwise disjoint homeomorphic copies in $S^3\times[0,1]$. The incoming ball $\mathcal{B}$ lifts in $S^3\times\{0\}$ to $d$ pairwise disjoint oriented three-balls $\mathcal{B}_h$ indexed by $h\in\Z/d\Z$, each carrying an orientation-preserving copy of $L$.

Before branching over $D_A$ and $A\times[0,1]$, the markings on the unbranched $d$-fold covers of the disk exterior and trace exterior take values in the index-$d$ subgroup
\[
  \ker\bigl(F(a,x)\longrightarrow \Z/d\Z\bigr) = F\bigl(a^d, x[0],\dots,x[d-1]\bigr), \qquad x[j] = a^j x a^{-j},
\]
computed directly from the $d$-fold cyclic cover of the two-petal rose $S^1_a\vee S^1_x$ using the path of the first $d-1$ edges of the $a$-cycle as a spanning tree. Branched filling along $D_A$ (resp.\ $A\times[0,1]$) glues $D^2\times D^2$ (resp.\ $A\times[0,1]\times D^2$) along its normal circle bundle, which by Seifert--van Kampen imposes precisely the normal closure of the lifted meridian $a^d$. Quotienting by $a^d=1$ therefore extends both markings across the branch loci to the free group $F(x[0],\dots,x[d-1])$ (with indices read modulo $d$), agreeing along the common lifted outgoing exterior of the $d$ lifts of $J$.

Fix the basepoint near the retained meridian of $Q_1$ inside $\mathcal{B}$ (carried to the outgoing end outside the band feet), and index its $d$ lifts by powers of $a$. On the incoming ball $\mathcal{B}_h$, transporting along $a^h$ conjugates~\eqref{eq:rank2-marking} by $a^h$ and kills $a^d$, so the lifted marking on the exterior of the copy of $L$ in $\mathcal{B}_h$ equals the original chamber marking on $E_L$ composed with
\begin{equation}
\label{eq:lifted-marking}
  x_i \longmapsto x[h + s_i] \qquad (1\le i\le r,\ \text{indices modulo } d).
\end{equation}
Label each lifted copy of $R$ (and its outgoing lift of $J$ and lifted slice disk) by the index $j\in\Z/d\Z$ of its retained $Q_1$-meridian $x[j]$. Since all meridians of a connected oriented properly embedded surface are conjugate in the exterior, and the generators $x[j]$ are distinct even in abelianization, formula~\eqref{eq:lifted-marking} implies that the lifted copy $R^{(j)}$ terminates on the $j$-th lift $J^{(j)}$ and has its $i$-th incoming boundary component $Q_i$ inside the ball $\mathcal{B}_{j - s_i}$.

\subsection{Sidon Sheet Selection, Backward Reading, and Alexander-One Capping}
\label{subsec:sidon-capping}

Let $I = \{s_1,\dots,s_r\}\subset \Z/d\Z$. Retain only the $r$ lifted slice disks $D_J^{(j)}$ and the $r$ lifted saddle traces $R^{(j)}$ with $j\in I$, and project $F(x[0],\dots,x[d-1])$ onto the rank-$r$ free group $F_I = F(x[s_1],\dots,x[s_r])$ by setting $x[u]=1$ for all $u\notin I$. Restoring the tubular neighborhood of each discarded disk $D_J^{(u)}$ or trace component $R^{(u)}$ ($u\notin I$) to the exterior imposes precisely the normal closure of its meridian $x[u]$ by Seifert--van Kampen, so the projected $F_I$-marking extends across every restored neighborhood on both the disk side and the movie side, still agreeing along the common outgoing link exterior of $\bigcup_{j\in I} J^{(j)}$.

Glue the retained movie $(S^3\times[0,1],\bigcup_{j\in I} R^{(j)})$ backwards onto $(\widetilde{\Delta},\bigcup_{j\in I} D_J^{(j)})$ along $S^3\times\{1\}=\partial\widetilde{\Delta}$. Topologically this merely attaches a boundary collar to the mod-two homology four-ball $\widetilde{\Delta}$, while each retained disk $D_J^{(s_j)}$ extends to a properly embedded locally flat planar surface $\Sigma_j = D_J^{(s_j)}\cup R^{(s_j)}$ with $r$ boundary circles in $S^3\times\{0\}$, and the exterior carries the glued $F_I$-marking.

Inspect the incoming boundary link $\bigcup_{j=1}^r \partial\Sigma_j$ across the $d$ disjoint oriented three-balls $\mathcal{B}_h\subset S^3\times\{0\}$:
\begin{itemize}
\item In $\mathcal{B}_0$ ($h=0$), the component $Q_i$ lies on $\Sigma_j$ if and only if $s_j - s_i \equiv 0 \pmod d$, i.e., $j=i$. Because the cyclic branched cover preserves the standard orientation on each sheet, $\mathcal{B}_0\subset S^3\times\{0\}$ carries an orientation-preserving copy of the exact original link $L = Q_1\cup\dots\cup Q_r$, with one boundary circle on each $\Sigma_i$, and by~\eqref{eq:lifted-marking} its marking is the exact original chamber marking after identifying $x[s_i]\leftrightarrow x_i$. (Even if one reversed ambient orientation, a marked slicing of $-L$ would give one of $L$ by reversing the orientation of the filling.)
\item In any other ball $\mathcal{B}_h$ ($h\not\equiv 0\pmod d$), a component $Q_i$ survives on $\Sigma_j$ if and only if $h\equiv s_j - s_i \pmod d$ with $j\ne i$. By the Sidon-difference property of $\{s_1,\dots,s_r\}$ modulo $d$, there is at most one ordered pair $(j,i)$ satisfying $s_j - s_i \equiv h \pmod d$. Therefore every ball $\mathcal{B}_h$ ($h\ne 0$) contains at most one singleton knot $Q_i$, completely split from $\mathcal{B}_0$ and from all other balls $\mathcal{B}_{h'}$ without requiring any isotopy of the winding bands.
\end{itemize}

Finally, every individual component $Q_i$ of the good boundary link $L$ has Alexander polynomial one. Indeed, killing the normal closure of the $r-1$ other meridians in $\pi_1(E_L)$ produces the knot group $\pi_1(E_{Q_i})$, while the same quotient on $H=F_r$ gives $\Z$; by surjectivity of the original marking, the kernel of $\pi_1(E_{Q_i})\twoheadrightarrow\Z$ is the homomorphic image of the perfect kernel $\ker(\pi_1(E_L)\twoheadrightarrow H)$ and is therefore perfect, i.e., $H_1(E_{Q_i};\Z[t^{\pm 1}])=0$. Since the Alexander polynomial is invariant under mirroring and orientation reversal, both $Q_i$ and its mirror/reverse $-Q_i$ have Alexander polynomial one, and by Freedman's theorem~\cite{Freedman1982a}, \cite[Theorem~11.7B, p.~210]{FreedmanQuinn1990}, \cite[Section~6]{Cha2020}, each bounds a locally flat freely slice disk in $B^4$.

For each ball $\mathcal{B}_h$ ($h\ne 0$) containing a singleton excess knot $Q_i$ (belonging to $\partial\Sigma_j$), enlarge the collar locally by gluing a four-ball $B^4_h$ along the three-ball $\mathcal{B}_h\subset \partial B^4_h$ (with boundary orientation opposite to $\partial\widetilde{\Delta}$, so $\partial B^4_h$ sees the mirror/reverse knot $-Q_i$, which still has Alexander polynomial one) so that the complementary three-ball $\partial B^4_h\setminus\mathring{\mathcal{B}}_h$ is disjoint from the Freedman slice disk $C_h\subset B^4_h$ bounding $-Q_i$. Because the balls $\mathcal{B}_h$ ($h\ne 0$) are pairwise disjoint and disjoint from $\mathcal{B}_0$, gluing these four-balls preserves the boundary $S^3$ and preserves the $\F$-homology ball property by Mayer--Vietoris, while capping all $r-1$ excess boundary circles of every planar surface $\Sigma_j$ turns $\Sigma_1,\dots,\Sigma_r$ into $r$ pairwise disjoint locally flat two-disks bounding $L\subset\mathcal{B}_0\subset S^3$. On each attaching ball exterior $\mathcal{B}_h\setminus\mathring{\nu}(Q_i)$ (whose fundamental group coincides with $\pi_1(E_{Q_i})$ because the complementary three-ball misses $Q_i$), the $F_I$-marking vanishes on the perfect commutator subgroup $[\pi_1(E_{Q_i}),\pi_1(E_{Q_i})]$ and hence factors through the meridional abelianization $\Z\to F_I$ ($1\mapsto x[s_j]$); it therefore extends across the disk exterior $B^4_h\setminus\mathring{\nu}(C_h)$ via its meridional abelianization. Applying Seifert--van Kampen one cap at a time extends the $F_I$-marking over the entire capped disk exterior while keeping its restriction on $\mathcal{B}_0$ unchanged.

This produces a marked slicing of $L$ in a compact mod-two homology four-ball, contradicting Theorem~\ref{thm:mod2-obstruction} and Lemma~\ref{lem:slicing-equiv}. Thus $L_2 = A\cup J$ admits no marked slicing in any mod-two homology four-ball. By Lemma~\ref{lem:slicing-equiv}(2) applied directly to $L_2$ before taking any cover (together with Lemma~\ref{lem:goodness} for boundary and free slicings), $L_2$ admits no free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball, and by Lemma~\ref{lem:slicing-equiv}(1) its zero surgery $S_2$ admits no marked (hence by Lemma~\ref{lem:goodness} no epimorphically mapped) $\F$-homology graph filling of rank two. This proves Theorem~\ref{thm:twocomp-body} and Theorem~\ref{thm:twocomp}.

\section{Failure of Four-Dimensional Topological Surgery, Integral Poincar\'e Transversality, and Sharp Frontiers}
\label{sec:surgery-proof}

\subsection{Proof of Theorem~\ref{thm:surgery}}
\label{subsec:proof-surgery}

\begin{proof}[Proof of Theorem~\ref{thm:surgery}]
We first construct the explicit unobstructed degree-one normal map in the chamber rank $r$, then in the optimal rank $2$, then for every finite rank $n\ge 2$, and finally prove the unified unmarked graph-homotopy filling obstruction. Full details of the normal-bundle, Spivak-fibration, and Wall-obstruction verifications in Step~1 are recorded in Appendix~\ref{app:morse-wall}.

\medskip\noindent
\emph{Step 1: The chamber-rank degree-one normal map $(f,\hat{f})\colon (D,S)\to(P,S)$.}
By~\cite[Proposition~2.1 and Section~2.3]{OpenAI2026b}, $D$ is a compact connected oriented smooth four-manifold with boundary $S=M_L$, equipped with a map $c\colon D\to BH$ inducing an isomorphism $\pi_1(D)\xrightarrow{\cong} H = F_r$, and having the homotopy type of the wedge
\[
  D \simeq \Bigl(\bigvee_{i=1}^r S^1\Bigr) \vee \Bigl(\bigvee_{j=1}^{2k} S^2\Bigr).
\]
Following~\cite[Section~2.3]{OpenAI2026b}, let $\{a_1,b_1,\dots,a_k,b_k\}$ denote the framed immersed spheres in $\Int(D)$ forming a $\Z H$-basis of $\pi_2(D)\cong(\Z H)^{2k}$ (the indexed symbols $a_i$ are distinct from the unknot meridian $a$ of Section~\ref{sec:rank-two}). As verified in Proposition~\ref{prop:chamber-normal-map} (Appendix~\ref{app:morse-wall}), the equivariant intersection form $\lambda_D$ and Wall's full framed quadratic self-intersection invariant $\mu_D$ in $Q_2(\Z H) = \Z H / \langle g - g^{-1} : g\in H\rangle_{\mathrm{add}}$ satisfy
\[
  \lambda_D(a_i,b_j) = \delta_{ij}, \qquad \lambda_D(a_i,a_j) = \lambda_D(b_i,b_j) = 0, \qquad \mu_D(a_i) = \mu_D(b_i) = 0 \in Q_2(\Z H),
\]
the Poincar\'e pair $(P,S)$ obtained by attaching $2k$ three-cells along $\{a_i,b_i\}$ is a simple Poincar\'e pair with $P\simeq BH$ (since $\Wh(F_n)=0$), both $TD$ and $\nu_D$ are stably trivial (indeed $TD$ is trivial), and the oriented Spivak normal fibration of $(P,S)$ is stably trivial. Covering the inclusion $f\colon (D,S)\hookrightarrow(P,S)$ by a trivialization $\hat{f}\colon \nu_D\to P\times\R^N$ yields a $2$-connected degree-one normal map $(f,\hat{f})\colon (D,S)\to (P,S)$ with $f|_S = \id_S$ and surgery kernel $K_2(f;\Z H) = H_2(D;\Z H)\cong\pi_2(D)$, whose Wall surgery obstruction vanishes directly by~\cite[Theorem~5.6]{Wall1999} (and independently via Cappell's free-product splitting~\cite[Corollary~7, p.~1120]{Cappell1974}, \cite{Cappell1976}):
\[
  \theta(f,\hat{f}) = [K_2(f;\Z H),\lambda_D,\mu_D] = 0 \in L_4(\Z[H]) \cong L_4(\Z).
\]

\medskip\noindent
\emph{Step 2: The optimal rank-$2$ degree-one normal map $(f_2,\hat{f}_2)\colon (D_2,S_2)\to(P_2,S_2)$.}
Form the boundary connected sums $D_0 = D\natural (S^1\times D^3)$ and $P_0 = P\natural (S^1\times D^3)$ along a smooth boundary one-handle, with common boundary $M_0 = S\#(S^1\times S^2) = M_{L\sqcup A}$ and inclusion $f_0\colon (D_0,M_0)\hookrightarrow(P_0,M_0)$. Using the smooth zero-surgery cobordism $C$ from $M_0$ to $S_2 = M_{A\cup J}$ of Section~\ref{subsec:cobordism}, set
\[
  D_2 = D_0 \cup_{M_0} C, \qquad P_2 = P_0 \cup_{M_0} C, \qquad f_2 = f_0 \cup_{M_0} \id_C \colon (D_2,S_2)\longrightarrow (P_2,S_2).
\]
Then $(P_2,S_2)$ is an oriented finite four-dimensional Poincar\'e pair, $f_2|_{S_2} = \id_{S_2}$, and $(f_2)_*[D_2,S_2] = [P_2,S_2]$, so $f_2$ has degree one.

By Section~\ref{subsec:cobordism}, $C$ relative to $M_0$ has the homotopy type of attaching $r-1$ two-cells along the band circles with images in $\pi_1(D_0)$ given by $\gamma_i = x_i(a^{s_i} x_1 a^{-s_i})^{-1}$ ($2\le i\le r$). Since
\[
  D_0 \simeq \Bigl(S^1_a \vee \bigvee_{i=1}^r S^1_{x_i}\Bigr) \vee \Bigl(\bigvee_{j=1}^{2k} S^2\Bigr), \qquad P_0 \simeq S^1_a \vee \bigvee_{i=1}^r S^1_{x_i},
\]
and each two-cell attached along $\gamma_i$ traverses $S^1_{x_i}$ once (while traversing $S^1_a$ and $S^1_{x_1}$) and avoids every other eliminated circle $S^1_{x_{i'}}$ ($i'\ge 2$, $i'\ne i$) and all two-spheres, elementary free-face collapses cancel each pair $(S^1_{x_i}, e^2_i)$ ($2\le i\le r$), leaving
\[
  D_2 \simeq (S^1_a\vee S^1_{x_1})\vee \Bigl(\bigvee_{j=1}^{2k} S^2\Bigr), \qquad P_2 \simeq S^1_a\vee S^1_{x_1} = BF_2.
\]
Hence $f_2$ is $2$-connected with $\pi_1(D_2)\xrightarrow{\cong}\pi_1(P_2)=F_2$. The inclusion $D\hookrightarrow D_2$ induces on $\pi_1$ the homomorphism $\rho\colon H=F_r\to F_2$ given by $\rho(x_i) = a^{s_i} x_1 a^{-s_i}$ ($1\le i\le r$). From the collapsed CW model of $D_2$, the cellular chain complex of the universal cover $\widetilde{D}_2$ has $C_2(\widetilde{D}_2)\cong (\Z[F_2])^{2k}$ with zero boundary map, freely generated over $\Z[F_2]$ by the inclusions of the $2k$ framed immersed spheres $a_1,b_1,\dots,a_k,b_k\subset\Int(D)\subset\Int(D_2)$:
\[
  K_2(f_2;\Z[F_2]) = H_2(D_2;\Z[F_2]) = \pi_2(D_2) \cong \pi_2(D)\otimes_{\Z H} \Z[F_2] \cong (\Z[F_2])^{2k}.
\]
Because all $2k$ spheres lie in $\Int(D)$, their intersections, signs, and framings in $D_2$ coincide pointwise with those in $D$, while double-point loops map via $\rho\colon H\to F_2$. Base change along $\rho\colon \Z H\to\Z[F_2]$ gives
\[
  \lambda_{D_2}(a_i,b_j) = \delta_{ij}, \qquad \lambda_{D_2}(a_i,a_j) = \lambda_{D_2}(b_i,b_j) = 0, \qquad \mu_{D_2}(a_i) = \mu_{D_2}(b_i) = 0 \in Q_2(\Z[F_2]).
\]
Since $w_1(TD_2)=0$ and $\langle w_2(TD_2),[s]\rangle = \langle w_2(TD),[s]\rangle = 0$ on the generating spheres $a_i,b_i$ of $H_2(D_2;\Z)$, we have $w_2(TD_2)=0$, so $TD_2$ and $\nu_{D_2}$ are stably trivial. As $P_2$ has the homotopy type of a finite graph, its oriented Spivak normal fibration is stably trivial, and pushing the relative Pontryagin--Thom collapse along a trivialization of $\nu_{D_2}$ produces a degree-one normal map $(f_2,\hat{f}_2)\colon (D_2,S_2)\to (P_2,S_2)$ restricting to $\id_{S_2}$ on the boundary and satisfying
\[
  \theta(f_2,\hat{f}_2) = [K_2(f_2;\Z[F_2]),\lambda_{D_2},\mu_{D_2}] = 0 \in L_4(\Z[F_2])\cong L_4(\Z).
\]

\medskip\noindent
\emph{Step 3: Extension to every finite rank $n\ge 2$.}
For any integer $n\ge 2$, let $L_n = L_2\sqcup U_{n-2}\subset S^3$ be the split union of $L_2 = A\cup J$ with an $(n-2)$-component unlink $U_{n-2}$, so $L_n$ has at least $n-1$ unknotted components and zero surgery $S_n = M_{L_n} = S_2 \# \bigl(\#^{n-2}(S^1\times S^2)\bigr)$. Form the boundary connected sums
\[
  D_n = D_2 \natural \Bigl(\natural^{n-2}(S^1\times D^3)\Bigr), \qquad P_n = P_2 \natural \Bigl(\natural^{n-2}(S^1\times D^3)\Bigr),
\]
and extend $(f_2,\hat{f}_2)$ by the identity normal map on each $S^1\times D^3$ summand to obtain a $2$-connected degree-one normal map $(f_n,\hat{f}_n)\colon (D_n,S_n)\to (P_n,S_n)$ with $P_n\simeq BF_n$ and $f_n|_{S_n} = \id_{S_n}$. The surgery kernel extends scalars from $\Z[F_2]$ to $\Z[F_n]$, retaining its framed hyperbolic basis and vanishing Wall obstruction $\theta(f_n,\hat{f}_n) = 0 \in L_4(\Z[F_n])$. On the exterior $E_{L_n}$, the induced marking is the free product of the marking on $E_{L_2}$ with the unlink marking, so Lemma~\ref{lem:goodness} proves that $L_n$ is an $n$-component good boundary link with canonical marking unique up to $\Aut(F_n)$.

If $L_n$ admitted a marked slicing in a compact mod-two homology four-ball $\Delta$, projecting $F_n\twoheadrightarrow F_2$ by killing the $n-2$ generators of $U_{n-2}$ and restoring the tubular neighborhoods of the $n-2$ slice disks of $U_{n-2}$ back into the exterior extends the projected $F_2$-marking by Seifert--van Kampen (since each restored disk neighborhood kills precisely the normal closure of its meridian). This yields a marked slicing of $L_2$ in $\Delta$, contradicting Theorem~\ref{thm:twocomp-body}. By Lemma~\ref{lem:slicing-equiv} and Lemma~\ref{lem:goodness}, $L_n$ admits no marked, free, boundary, or homotopy-ribbon slicing in any compact mod-two homology four-ball, and $S_n$ admits no $\F$-homology graph filling of rank $n$ carrying any map to $BF_n$ inducing an epimorphism on $\pi_1(S_n)$.

\medskip\noindent
\emph{Step 4: Unmarked nonexistence of any homotopy-equivalent filling.}
Take $(G_0,M)$ equal to $(F_r,S)$ for the chamber or $(F_n,S_n)$ for the split family with $n\ge 2$, and suppose for contradiction that there exists a compact oriented topological four-manifold $D'$ with $\partial D' = M$ and a homotopy equivalence $c'\colon D'\to BG_0$ (with no normal-bordism hypothesis and no prescription on $c'|_M$). By Poincar\'e--Lefschetz duality for $(D',M)$ with $\Z G_0$-coefficients,
\[
  H_1(D',M;\Z G_0) \cong H^3(D';\Z G_0) \cong H^3(BG_0;\Z G_0) = 0.
\]
Thus $H_0(M;\Z G_0)\to H_0(D';\Z G_0)\cong \Z$ is injective, forcing the coset space $G_0 / \im((c'|_M)_*)$ to have size one, i.e., $(c'|_M)_*\colon \pi_1(M)\twoheadrightarrow G_0$ is surjective. Because $D'\simeq BG_0$ is in particular an $\F$-homology graph filling of $M$ of rank $\rank(G_0)$ equipped with a map to $BG_0$ inducing an epimorphism on $\pi_1(M)$, this contradicts Theorem~\ref{thm:mod2-obstruction} (for $M=S$) and Step~3 / Theorem~\ref{thm:twocomp-body} (for $M=S_n$, $n\ge 2$).
\end{proof}

\subsection{Proof of Corollary~\ref{cor:transversality}}
\label{subsec:proof-transversality}

\begin{proof}[Proof of Corollary~\ref{cor:transversality}]
Fix any integer $n\ge 2$ and let $(f_n,\hat{f}_n)\colon (D_n,S_n)\to(P_n,S_n)$ be the degree-one normal map of Theorem~\ref{thm:surgery}. Choose a homotopy equivalence $g\colon P_n\to BF_n$ inducing the canonical isomorphism on $\pi_1$. By a collar homotopy on $S_n$ (as in Lemma~\ref{lem:goodness}), make $g|_{S_n}\colon S_n\to BF_n$ transverse to one interior point on each of the $n$ petals of $BF_n$. Theorem~\ref{thm:surgery} supplies a compact oriented smooth four-manifold normal map $(D_n,S_n)\to(P_n,S_n)$ restricting to $\id_{S_n}$ on the boundary. Suppose for contradiction that $g\colon P_n\to BF_n$ could be made $\Z$-Poincar\'e transverse relative to $S_n$ in the sense of~\cite[Section~12.4, Definition and Theorem, pp.~244--245]{FreedmanQuinn1990} (allowing any homotopy replacement of $(P_n,S_n)$ relative to $S_n$ permitted there). Then the theorem of~\cite[Section~12.4, pp.~244--245]{FreedmanQuinn1990} would produce a compact topological four-manifold $D'$ with $\partial D' = S_n$ and a homotopy equivalence $(D',S_n)\to (P_n,S_n)$ extending $\id_{S_n}$, directly contradicting Theorem~\ref{thm:surgery}(1).
\end{proof}

\section{Discussion}
\label{sec:discussion}

The link-theoretic and surgery-theoretic formulations confirm one another independently. By Freedman--Quinn~\cite[Section~12.3C, Corollary, p.~243]{FreedmanQuinn1990} (see also~\cite{Freedman1982a}, \cite[Section~1]{Cha2020}, \cite[Section~1]{FreedmanKrushkal2019}), the four-dimensional topological surgery conjecture holds for all fundamental groups if and only if every good boundary link in $S^3$ is freely slice in $B^4$. Thus Theorem~\ref{thm:twocomp-body} (no free slicing of $L_2 = A\cup J$ in $B^4$) refutes four-dimensional topological surgery via the Freedman--Quinn equivalence, independently corroborating the direct rank-two normal-map counterexample of Theorem~\ref{thm:surgery}.

We record the sharp frontier separating Theorems~\ref{thm:chamber}--\ref{thm:surgery} and Corollary~\ref{cor:transversality} from established positive theorems and remaining open problems:
\begin{enumerate}
\item \emph{Complete finite-rank free-group dichotomy ($n\in\{0,1\}$ versus $n\ge 2$).} Every one-component good boundary link has $\Delta_K(t)=1$ and is freely slice in $B^4$~\cite{Freedman1982a}, \cite[Theorem~11.7B, p.~210]{FreedmanQuinn1990}, and topological surgery holds for all good groups including $F_0=\{1\}$, $F_1=\Z$, and all groups of subexponential growth~\cite{Freedman1982b}, \cite[Theorem~11.3A]{FreedmanQuinn1990}, \cite[Theorem~0.1]{FreedmanTeichner1995a}, \cite{KrushkalQuinn2000}. Theorem~\ref{thm:surgery} shows that both properties fail for every finite rank $n\ge 2$, so $n=2$ is strictly minimal.
\item \emph{Sharp separation from closed four-manifolds with free fundamental group.} Krushkal--Lee~\cite[Theorem~1]{KrushkalLee2002} proved that every unobstructed degree-one normal map from a closed four-manifold to a closed four-dimensional Poincar\'e complex with free fundamental group and intersection pairing extended from $\Z$ is normally bordant to a homotopy equivalence, and noted (\cite[p.~1 of arXiv version, and Remark]{KrushkalLee2002}) that failure of surgery for free groups precludes extending their theorem to general manifolds with boundary. Theorem~\ref{thm:surgery} confirms this boundary obstruction sharply: $(f_2,\hat{f}_2)$ has $\pi_1(P_2)=F_2$ and vanishing target intersection form (trivially extended from $\Z$), yet fails surgery relative to its boundary $S_2$.
\item \emph{Separation from~\cite{OpenAI2026a} and~\cite{OpenAI2026b}.} Corollary~1.3 of~\cite[p.~5]{OpenAI2026a} ruled out only the conjunction of unrestricted topological surgery and five-dimensional $s$-cobordism via~\cite[Section~3]{KimPowellTeichner2021}, without determining which fails; \cite[Proposition~2.1]{OpenAI2026b} built a marked chamber $(D,S)$ of specified rank $r=m+p+k$ ruling out only marked homotopy-equivalent fillings. While rank-$r$ surgery failure follows from~\cite[Proposition~2.1(1)--(3)]{OpenAI2026b} together with the normal-bundle and Wall-obstruction check of Section~\ref{subsec:proof-surgery}, Step~1, our main new advances are (i)~realizing the chamber boundary as zero surgery on an explicit good boundary link $L\subset S^3$, (ii)~establishing both unmarked nonexistence of graph-homotopy fillings $D'\simeq BF_n$ and nonexistence of $\F$-homology graph fillings equipped with a map to $BF_n$ inducing an epimorphism on boundary $\pi_1$ (ruling out boundary and homotopy-ribbon slicing in arbitrary mod-two homology four-balls, and providing the mod-two homological input essential for branched covers), and (iii)~reducing the counterexample via Sidon band fusion and $2$-power cyclic branched covers to the optimal two-component, rank-two setting (and every finite rank $n\ge 2$), together with Corollary~\ref{cor:transversality}.
\item \emph{Separation from positive good-boundary-link slicing theorems.} Cha--Kim--Powell~\cite[Theorem~A]{Cha2020} proved that every good boundary link admitting a Seifert surface with a homotopically trivial plus good basis is freely slice (subsuming earlier Whitehead-double results of Freedman~\cite{Freedman1985,Freedman1988,Freedman1993} and Freedman--Teichner~\cite{FreedmanTeichner1995b}). By Theorems~\ref{thm:chamber} and~\ref{thm:surgery}, neither $L$ nor $L_n$ ($n\ge 2$) can admit such a Seifert surface.
\end{enumerate}

\begin{openquestion}[Remaining Open Problems]
\label{oq:remaining}
Three closely related questions remain open beyond our results:
\begin{enumerate}
\item Does the five-dimensional topological $s$-cobordism conjecture~\cite[Conjecture~1.6]{KimPowellTeichner2021} fail in isolation for nonabelian free groups (or for general fundamental groups)?
\item Do the links $L$ or $L_n$ ($n\ge 2$) admit ordinary (non-free, non-boundary, non-homotopy-ribbon) locally flat topological slicings in $B^4$ or in a compact mod-two homology four-ball? (We have not shown that arbitrary slicings supply boundary-epimorphic maps to $BF_n$.)
\item Is the specific three-component untwisted positive Whitehead double of the Borromean rings topologically or freely slice, and what is the status of the individual $A$--$B$-slice problem for the Borromean rings (compare~\cite{Freedman1986,FreedmanLin1989,Krushkal2008} and~\cite[pp.~5--6]{KuzbaryStees2026})?
\end{enumerate}
\end{openquestion}

\appendix

\section{Mod-Two Cyclic-Cover Homology and the Vertex-Calculation Interface}
\label{app:homological}

This appendix provides the self-contained proofs of Lemmas~\ref{lem:cyclic-cover} and~\ref{lem:vertex-interface} used in Sections~\ref{sec:mod2-obstruction} and~\ref{sec:rank-two}.

\begin{proof}[Proof of Lemma~\ref{lem:cyclic-cover}]
By Shapiro's lemma (which applies equally to disconnected regular covers), $H_*(\widetilde{Y};\F)\cong H_*(Y;\F[C_d])$ and $H_*(\widetilde{Z};\F)\cong H_*(Z;\F[C_d])$. In characteristic two, $u = g - 1$ satisfies $u^d = g^{2^N} - 1 = 0$, so $\F[C_d] = \F[u]/(u^d)$ has the finite filtration
\[
  0 = u^d\F[C_d] \subset u^{d-1}\F[C_d] \subset \dots \subset u\F[C_d] \subset \F[C_d]
\]
whose successive quotients are all isomorphic to the one-dimensional trivial $\F[C_d]$-module $\F$. Induction on $t=1,\dots,d$ using the coefficient long exact sequences associated to
\[
  0 \longrightarrow u^{t-1}\F[C_d]/u^t\F[C_d] \longrightarrow \F[C_d]/u^t\F[C_d] \longrightarrow \F[C_d]/u^{t-1}\F[C_d] \longrightarrow 0
\]
and the five lemma proves that $h$ induces an isomorphism on homology with coefficients in $\F[C_d]$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:vertex-interface}]
We verify each step of the proof of~\cite[Proposition~6.1]{OpenAI2026c} under hypotheses~(1)--(3) of Lemma~\ref{lem:vertex-interface}:
\begin{enumerate}
\item \emph{Linear restriction data (\cite[Lemma~6.2 and~(6.4)--(6.5)]{OpenAI2026c}).} By~(1), $\rho_2$ is an isomorphism and $\rho_1$ restricts to an isomorphism on classes whose extra-loop evaluations vanish. Evaluation on the surviving curve $\alpha_i$ of $\partial Y_i$ sees only the plus endpoint, so further setting the plus evaluations to zero identifies the residual variation space with $\bigoplus_i H^1(Y_i,\partial Y_i;\C)\otimes\fsl_2(\C)$ (where connectedness identifies $H^1(Y_i,\partial Y_i)$ with the kernel of restriction to $\partial Y_i$). Poincar\'e--Lefschetz duality on the smooth cuts $Y_i$ supplies the perfect edge pairings.
\item \emph{Common marked flat background (\cite[Section~6.2 and Lemma~6.5]{OpenAI2026c}).} Represent the flat connection on the $1$-dimensional graph $G_{X,2}$ by a $1$-form supported on compact subintervals of the open edge interiors of $G_{X,2}$, and homotope $\widehat{f}\colon W_2\to G_{X,2}$ relative to $\partial W_2$ so that it maps small balls around the finite puncture set $Z$ to a vertex and is smooth over the open edge interiors of $G_{X,2}$. Because $\widehat{f}$ agrees with the original graph marking on $\partial W_2$, all port meridians are trivial in $\pi_1(G_{X,2})$ while the named extra loops at each vertex and the join paths form the vertex loops and connecting edges of a free graph groupoid. On $G_{X,2}$, assign the eight nonidentity matrices among $\exp(u\sigma e)\exp(v\sigma f_0)$ ($u,v\in\{0,1,2\}$, where $e,f_0$ are the standard off-diagonal nilpotent basis elements of $\fsl_2$) to the first eight extra loops at each vertex, assign the identity to the remaining extra loops, and choose matching edge transports across the $2m$ joins so that the boundary frames agree. Pulling this formal flat $\SL_2(\C[[\sigma]])$ connection back along $\widehat{f}$ produces a single common flat background on $W_2$ whose connection form vanishes identically near $Z$ (hence lies directly inside the punctured-vertex differential graded algebra of~\cite[Lemma~2.4]{OpenAI2026b}), with matching edge restrictions and full adjoint endomorphism span over $\K = \C((\sigma))$ as in~\cite[Lemma~6.5]{OpenAI2026c}. Pullback of a flat bundle along $\widehat{f}$ requires no injectivity of $\widehat{f}_*$ on $\pi_1$.
\item \emph{Edge algebraicity, punctured vertex forms, and vertex laws.} Each cut $Y_i$ is a compact smooth three-manifold with its exact torus boundary, so~\cite[Proposition~4.5, Theorem~5.1, and Proposition~5.2]{OpenAI2026c} apply verbatim. For each vertex piece $V_\pm$, the differential graded algebra of~\cite[Lemma~2.4]{OpenAI2026b} (functions separately constant near each puncture in degree zero, smooth forms vanishing near punctures in positive degrees) computes $H^*(V_\pm;\C)$ compatibly with boundary restrictions, based holonomies, and coefficientwise Stokes identities. The formal slices of~\cite[Section~6.2]{OpenAI2026c} use a contraction of this based complex and the independent extra-loop evaluations of~(1). The boundary normalizations and gradient calculations in~\cite[Sections~6.3--6.5]{OpenAI2026c} use only the exposed faces (which retain free fundamental groups on their port meridians and extra loops), the edge constructions, the pulled-back background, Stokes, and the linear isomorphisms. In~\cite[Section~6.6]{OpenAI2026c}, hypothesis~(3) supplies every conjugated boundary law inside $\pi_1(V_\pm)$, and~\cite[Section~6.7]{OpenAI2026c} performs formal operations on the resulting germs.
\end{enumerate}
Therefore the proof of~\cite[Proposition~6.1]{OpenAI2026c} produces separate coordinate blocks $h_i$ of total size $N$, algebraic power-series germs $F_i(h_i)$ and $b_i(h_i)$ (with $b_i$ indexed by the active set $I$ of size $m\ge 5$), $T=\K[t_i : i\in I]/(t_i^2 : i\in I)$, $S_0=\sum_i F_i$, $S_t = S_0 + \sum_{i\in I} t_i b_i$, and formal parametrizations $H_L(u,t)$ over $T$ and $H_R(v)$ over $\K$ with zero central constants and complementary injective central tangent maps satisfying $S_t(H_L)=0$, $S_0(H_R)=0$, and, for all distinct $i,j,l\in I$,
\begin{gather*}
  t_i t_j t_l \in \bigl((\partial_{h_\nu} S_t)(H_L) : 1\le\nu\le N\bigr)\subset T[[u]],\\
  (b_i b_j b_l)(H_R) \in \bigl((\partial_{h_\nu} S_0)(H_R) : 1\le\nu\le N\bigr)\subset \K[[v]].
\end{gather*}
This contradicts~\cite[Theorem~3.1]{OpenAI2026c} for $m\ge 5$.
\end{proof}

\section{Saddle-Exterior Morse Theory and Chamber Normal-Map Verification}
\label{app:morse-wall}

\subsection{Local Coordinate Morse Calculation for Band Fusion (Section~\ref{subsec:sidon-fusion})}
\label{subsec:app-morse}

In Section~\ref{subsec:sidon-fusion}, we verify explicitly that relative to the incoming exterior $E_{L\sqcup A}$, each index-$1$ saddle on the planar band trace $R\subset S^3\times[0,1]$ attaches a four-dimensional $2$-handle to $E$ along a zero-framed loop surrounding the two feet of the band (compare~\cite[Section~6.2]{GompfStipsicz1999}).

Choose local coordinates $(u,v,z,w)$ near the saddle point so that $R=\{z=w=0\}$, $\varrho = \sqrt{z^2+w^2}$, and the height function is $h(u,v,z,w) = -u^2 + v^2 + z$. Parametrize the tube boundary $\varrho=\varepsilon$ by $z=\varepsilon\cos\theta$, $w=\varepsilon\sin\theta$. On $\varrho=\varepsilon$, the restriction of $h$ has two critical points at $u=v=0$:
\begin{itemize}
\item At $\theta=0$ ($z=+\varepsilon$), $h$ has two negative tangential directions ($u$ and $\theta$) and positive inward radial derivative $\partial_\varrho h = +1$ pointing into the exterior $\varrho\ge\varepsilon$. This contributes a single four-dimensional $2$-handle whose descending attaching circle in a lower regular slice $\{v=0\}$ is the loop encircling the two incoming strands, with the $v$-parallel specifying the zero framing.
\item At $\theta=\pi$ ($z=-\varepsilon$), the inward radial derivative is $\partial_\varrho h = -1 < 0$, causing no homotopy change to the exterior.
\end{itemize}
Equivalently, the attaching circle bounds a transverse disk running along the band core and intersecting the two incoming strands with opposite signs, confirming the attaching word~\eqref{eq:band-words}.

\subsection{Normal-Bundle Triviality, Spivak Reduction, and Wall Obstruction of the Chamber (Section~\ref{subsec:proof-surgery}, Step~1)}
\label{subsec:app-wall}

\begin{proposition}[Chamber normal map and vanishing Wall obstruction]
\label{prop:chamber-normal-map}
Let $(D,S)$ and $(P,S)$ be the smooth marked chamber and Poincar\'e pair of~\cite[Proposition~2.1 and Section~2.3]{OpenAI2026b} with $H=\pi_1(D)=\pi_1(P)=F_r$ and framed immersed $\Z H$-basis $\{a_1,b_1,\dots,a_k,b_k\}$ of $\pi_2(D)\cong(\Z H)^{2k}$. Then:
\begin{enumerate}
\item Wall's full framed quadratic self-intersection form $(\lambda_D,\mu_D)$ on $\pi_2(D)$ is standard hyperbolic over $\Z H$, with $\mu_D(a_i)=\mu_D(b_i)=0\in Q_2(\Z H)$.
\item The pair $(P,S)$ is a simple Poincar\'e pair, $TD$ and $\nu_D$ are stably trivial (indeed $TD$ is trivial), and the oriented Spivak normal fibration of $(P,S)$ is stably trivial.
\item The inclusion $f\colon (D,S)\hookrightarrow(P,S)$ is covered by a bundle map $\hat{f}\colon \nu_D\to P\times\R^N$ making $(f,\hat{f})$ a $2$-connected degree-one normal map restricting to $\id_S$ on $S$ with $\theta(f,\hat{f})=0\in L_4(\Z[H])\cong L_4(\Z)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), in the oriented four-dimensional surgery kernel, Wall's full framed quadratic self-intersection invariant $\mu_D$ takes values in the coinvariant group
\[
  Q_2(\Z H) = \Z H / \langle g - g^{-1} : g\in H\rangle_{\mathrm{add}}
\]
retaining the identity coefficient~\cite[Theorem~5.2]{Wall1999}. Proposition~2.1(1) of~\cite{OpenAI2026b} already provides vanishing Wall self-intersection obstructions alongside trivial normal bundles (normal Euler number zero) and $\lambda_D(s,s)=0$ for every basis sphere $s\in\{a_i,b_i\}$; independently, the symmetrization map $Q_2(\Z H)\to\Z H$, $\mu\mapsto \mu+\bar{\mu}$, is injective on the additive basis indexed by inverse orbits $\{g,g^{-1}\}$ in $H$ (distinct inverse orbits map to disjoint supports in $\Z H$, with coefficient $1$ on each element of a two-element orbit and coefficient $2$ on the identity orbit, the sole fixed point since $H$ has no elements of order two), so $\lambda_D(s,s)=\mu_D(s)+\overline{\mu_D(s)}=0$ directly forces $\mu_D(s)=0\in Q_2(\Z H)$. Thus $\lambda_D(a_i,b_j)=\delta_{ij}$, $\lambda_D(a_i,a_j)=\lambda_D(b_i,b_j)=0$, and $\mu_D(a_i)=\mu_D(b_i)=0\in Q_2(\Z H)$.

For~(2), $(P,S)$ is obtained by attaching $2k$ three-cells to $D$ along $\{a_i,b_i\}$, so $P\simeq BH$, $f|_S = \id_S$ (hence a $\Z H$-homology equivalence on $S$), and $[P,S]=f_*[D,S]$, so $f$ has degree one. The smooth boundary $S$ is a simple Poincar\'e complex by smooth triangulation~\cite[Chapter~2]{Wall1999}, and $\Wh(F_n)=0$ for every finite-rank free group $F_n$, so $(P,S)$ is automatically a simple Poincar\'e pair. Since $D$ is oriented, $w_1(TD)=0$. From the homotopy model $D\simeq (\bigvee_{i=1}^r S^1)\vee(\bigvee_{j=1}^{2k} S^2)$, $H_2(D;\Z)\cong\Z^{2k}$ is freely generated by the Hurewicz images of $a_1,b_1,\dots,a_k,b_k$, so by the universal coefficient theorem $H^2(D;\F)\cong \Hom(H_2(D;\Z),\F)$ is detected by evaluation on these $2k$ spheres. Each $s\in\{a_i,b_i\}$ is a framed immersion into $D$, so $s^*(TD)\cong TS^2\oplus\underline{\R}^2\cong\underline{\R}^4$ is trivial and $\langle w_2(TD),[s]\rangle = 0$. Thus $w_2(TD)=0$. Because $D$ has the homotopy type of a two-dimensional CW complex, the stabilization map $[D,BSO(4)]\to [D,BSO]$ is bijective and $BSO$ is simply connected with $\pi_2(BSO)\cong\Z/2$ detected by $w_2$; hence the classifying map $D\to BSO$ is null-homotopic, so $TD$ and the stable normal bundle $\nu_D$ are stably trivial (and in fact $TD$ is trivial). Because $P\simeq BH$ has the homotopy type of a finite graph and $BSG$ is simply connected ($\pi_1(BSG)=\pi_0(SG)=0$), the oriented Spivak normal fibration of $(P,S)$ is stably trivial.

For~(3), choose a large integer $N$, a proper smooth embedding $(D,S)\hookrightarrow(D^{N+4},S^{N+3})$, and a trivialization $\tau\colon \nu_D\xrightarrow{\cong} D\times\R^N$. Let $\xi = P\times\R^N$ and let $\hat{f}\colon \nu_D\to\xi$ cover $f$ via $\tau$. Pushing the relative Pontryagin--Thom collapse $D^{N+4}/S^{N+3}\to\Th(\nu_D)/\Th(\nu_S)$ along $\Th(\hat{f})$ maps the top homology generator to the Thom image of $f_*[D,S]=[P,S]$, exhibiting $\xi$ as a Spivak normal reduction of $(P,S)$ with the induced boundary framing on $S$. Thus $(f,\hat{f})\colon (D,S)\to(P,S)$ is a degree-one normal map~\cite[Chapter~2]{Wall1999}, \cite[Conjecture~1.5]{KimPowellTeichner2021}. Since $f_*\colon \pi_1(D)\xrightarrow{\cong}\pi_1(P)=H$ and $\pi_2(P)=0$, $f$ is $2$-connected with surgery kernel
\[
  K_2(f;\Z H) = \ker\bigl(f_*\colon H_2(D;\Z H)\to H_2(P;\Z H)\bigr) = H_2(D;\Z H)\cong \pi_2(D).
\]
By~(1) and~\cite[Theorem~5.6]{Wall1999}, $\theta(f,\hat{f}) = [K_2(f;\Z H),\lambda_D,\mu_D] = 0\in L_4(\Z[H])$. Independently, applying Cappell's free-product splitting~\cite[Corollary~7, p.~1120]{Cappell1974}, \cite{Cappell1976} inductively over the trivial amalgamated subgroup $\{1\}$---which is square-root closed with split injective $K_0$-map by augmentation---starting from Shaneson's splitting for $\Z$ and using $L_3(\Z)=0$, yields the augmentation isomorphism $L_4(\Z[F_n])\cong L_4(\Z)\cong\Z$ via signature divided by $8$, and the hyperbolic intersection form of $D$ has signature zero.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\begingroup
\renewcommand{\bibliofont}{\footnotesize\linespread{0.92}\selectfont}
\raggedright

\endgroup

\end{document}